\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{needspace}
\definecolor{ink}{HTML}{194560}
\definecolor{rust}{HTML}{974626}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A criterion for the Elliott--Halberstam conjecture using Dirichlet zeros in a common window},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{4\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\QQ}{\mathcal Q}
\newcommand{\Rr}{\mathcal R}

\newcommand{\TT}{\mathcal T}

\newcommand{\ch}{\boldsymbol\chi}

\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\arcosh}{arcosh}
\begin{document}
\begin{center}
{\LARGE\bfseries A criterion for the Elliott--Halberstam conjecture\\[3pt]
using Dirichlet zeros in a common window\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Can one test the distribution of primes in progressions using
only zeros whose ordinates lie in a single bounded interval?
We give an unconditional equivalence between the Elliott--Halberstam
conjecture and a cancellation estimate for pairs of distinct
primitive Dirichlet characters of the same conductor. Each test
uses one interval for all conductors and all residue classes.
For a conductor limit $X^{1-b-o(1)}$, the length of the interval
is independent of $X$ and is $(2/\pi)\log(1/b)+O(1)$ as
$b\downarrow0$. A finite grid of centres suffices.
The class with largest error may vary with the modulus.
Two zero density estimates allow us to use the width
calculated on the critical line without assuming that
the zeros lie there. At $b=0.01$ an interval of length
less than $3.53$ suffices for a test implying level $0.98434$.

A Mellin transform normalised at both $1/2$ and $1$ links
the test to sharp prime counts. Under specified boundary
bounds we determine the exact threshold for the length
in an extremal problem for the strip. The equivalence extends to products
of any fixed positive even number of character sums over
zeros. We can discard every tuple for which a product of
small powers of its characters, with exponents not all
zero, has small conductor.

We compute the mixed second moment of the zero sums at
two prescribed heights. We prove an asymptotic large
sieve formula for arbitrary coefficients $a_p$ on primes up
to $N\le Q^{1.001}$ and primitive conductors in $(Q/2,Q]$.
Its error is $o(Q^2\sum_{p\le N}|a_p|^2)$
for $N\le Q^{1+o(1)}$. Even after the exclusions,
taking absolute values separately for each tuple loses a
power of $X$ at every height. The signed estimate remains open.
\end{abstract}
\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.22em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\section{Can one interval test every conductor?}\label{sec:problem}

A zero of a Dirichlet $L$-function contributes to the count of
primes in every reduced class. The choice of class changes the phase
of this contribution. Squaring the error pairs the zeros, and the
class disappears from a pair if the two characters are the same.
Suppose we drop every such pair and use only zeros whose
ordinates lie in one bounded interval, the same for every
modulus. How much of the original error can we recover?

The order of the operations matters even for two characters.
Give distinct characters $\chi,\psi$ the same coefficient one.
The two cross terms add up to
$2\Re(\overline{\chi(a)}\psi(a))$. Their average over the
reduced classes vanishes by orthogonality, yet at $a=1$
their sum is two. We will keep the class until after the
character sum. The problem is then to recover sharp counts
with the class chosen separately at each modulus.

All logarithms are natural unless a base is indicated.
Write $\Lambda$ for the von Mangoldt function. For $u\ge0$ put
\[
  \Delta(u;q,a)=
    \sum_{\substack{n\le u\\n\equiv a\bmod q}}\Lambda(n)
                      -\frac{u}{\varphi(q)}.
\]
We use the following form of the Elliott--Halberstam conjecture
\cite{EH}. For each $0<\delta<1$ and $A>0$,
\begin{equation}\label{eq:EH}
   \sum_{q\le x^{1-\delta}}\max_{(a,q)=1}
           \abs{\Delta(x;q,a)}
                \ll_{\delta,A} x(\log x)^{-A}. \tag{EH}
\end{equation}
The same assertion with $\sup_{0\le u\le x}$ inside the sum will
follow in the reverse direction of our criterion. All the maxima
over $a$ are over reduced classes modulo the indicated modulus.
We include $q=1$, with one class and $\varphi(1)=1$.

\subsect{A first version}
Fix $0<b<1/4$. For an integer $L\to\infty$ set
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 X=e^L,\qquad R=X^{1-b},\qquad Q=R\exp(-L^{1/3}),\\
 h=e^{b/2}-1,\qquad T=\pi^{-1}\arsinh(4/h).
 \end{gathered}
\end{equation}
We want a weight that preserves the main term at the pole
$s=1$ and keeps the contributions on $\Re s=1/2$ in scale.
The choice of $h$ makes $e^{b/2}=1+h$. Define
\begin{equation}\label{eq:F}
 F(s)=\left(\frac{e^{b(1-s)}}{1+h\sin(\pi s)}\right)^L,\qquad
 Z_\chi(t)=
    \sum_{\substack{\rho=\beta+i\gamma\\|\gamma-t|\le T}}
                     X^{\rho-1/2}F(\rho-it).
\end{equation}
The sum runs over the nontrivial zeros of the primitive Dirichlet
$L$-function of $\chi$ in $0<\beta<1$, counted with multiplicity.
The ordinates at both endpoints are included.
For $B>0$ let
\[
                 \TT_B=\{j/L:j\in\Z,\ |j|\le L^{B+1}\}.
\]
In particular, for fixed $b,B$ each primitive character of conductor at most $Q$
contributes
$O_{b,B}(L)$ zeros to any one test.

\begin{thm}\label{th:pair}
Conjecture \eqref{eq:EH} is equivalent to the following assertion.
For every $0<b<1/4$ and $A,B>0$,
\begin{equation}\label{eq:pair}
 \max_{t\in\TT_B}
 \sum_{q\le Q}\frac{1}{\varphi(q)}
 \max_{(a,q)=1}\left|
   \sum_{\substack{\chi,\psi\bmod q\ {\rm primitive}\\\chi\ne\psi}}
       \overline{\chi(a)}\,\psi(a)\,Z_\chi(t)\overline{Z_\psi(t)}
                   \right| \ll_{b,A,B} X L^{-A}.
\end{equation}
One may take $b$ in any fixed sequence tending to zero.
\end{thm}

The maximum over $t$ is outside the sum over $q$.
For each fixed $t$ one can still take the worst class for
each $q$. Thus the ordinates in
one test, across all conductors and all classes, lie in
$[t-T,t+T]$. Its length satisfies
\[
                       2T=\frac2\pi\log(16/b)+o(1)\qquad(b\downarrow0),
\]
since $h\sim b/2$ and $\arsinh x=\log(2x)+o(1)$ as $x\to\infty$.
There is no hypothesis on the real parts of the zeros. For a
zero on the critical line the summand in \eqref{eq:F} has the
particularly simple form
\begin{equation}\label{eq:line}
    e^{ib Lt} R^{i\gamma}
       \left(\frac{1+h}{1+h\cosh(\pi(\gamma-t))}\right)^L.
\end{equation}
The initial phase cancels between two such zeros.

\subsect{The two scales}
To understand the normalisation, let $W$ have Mellin transform $F$.
The test for the primes weights an integer $n$ by $W(n/X)$.
The identity $F(1)=1$ makes its main term $X/\varphi(q)$.
The part of the weight carrying this mass is centred at
\begin{equation}\label{eq:Y}
           Y=X^{1+d},\qquad d=\pi h-b>0,
\end{equation}
as can be read from $F'(1)=dL$. We recover sharp counts at $Y$.
In particular, a bound with $b$ fixed in \eqref{eq:pair} will
give distribution at every level strictly below
$(1-b)/(1+d)$, provided $A,B$ are arbitrary.

For example, at $b=1/100$ the half-width $T$ is less than $2.35$.
We have $d=0.005747\ldots$ and $(1-b)/(1+d)=0.984342\ldots$.
A proof of the estimate at this $b$ would give every level
up to and including $0.98434$. The interval in \eqref{eq:F}
has length less than $4.70$. In fact, we can use
\begin{equation}\label{eq:shortT}
       T_*=\frac{1}{\pi}\arcosh\frac{e^{(1-b)/2}-1}{h}
\end{equation}
in place of $T$, giving length less than $3.53$ in this
example. The estimate itself is open. To see the origin of
$T_*$, bound the absolute contribution of each zero in
\eqref{eq:line} by $X^{b-1/2}$ once $|\gamma-t|\ge T_*$.
This calculation on one line suffices for the whole strip
when combined with two uses of zero density in
Section~\ref{sec:short}.

There is a second normalisation, $F(1/2)=1$. This keeps the
mean square over the characters small enough to discard the
pairs with $\chi=\psi$. In the mean square the relevant
integers have logarithms within order $\sqrt L$ of $\log R$.
We put the upper limit $Q$ just below $R$ to keep that region
close to the conductor while making $QX^b$ smaller than
$X$ by every power of $\log X$. The latter saving pays for
the cost of terms lost in passing to primitive characters,
estimated on the line $\Re s=0$.

These choices also allow us to measure the cost of taking
absolute values in the inner sum of \eqref{eq:pair}. At
\emph{every} height in the grid, the resulting expression
has size at least a constant times $Q^2\sqrt L$, even after
the further exclusions of Section~\ref{sec:criterion}.
The mixed second moment at two prescribed heights locates the
scale of $|Z_\chi|$. A shorter sum over primes then detects
enough large values to give this lower bound.

\subsect{Comparison with other criteria}
Y{\i}ld{\i}r{\i}m \cite[pp.~325--326]{Yil} averaged over pairs of
characters of the same modulus. He related a conjecture on
these pairs to primes in progressions to prime moduli.
Kandhil, Languasco and Moree \cite[(5)--(7), Conjecture~2,
Theorem~4 and Corollary~5]{KLM} pair zeros from all characters
with the class dependence in \eqref{eq:pair}. Under the
generalised Riemann hypothesis (GRH) they show that their
pair correlation conjecture would imply the corrected Montgomery
bound for individual progressions up to $q\le x^{1-\eps}$
and hence Elliott--Halberstam.
See also their Hypothesis~2 and Theorems~4 and~5 on
individual progressions and the least prime \cite{KLM2}.

The sharp cutoffs in Conjecture~2 of \cite{KLM} present
an obstruction.
Henriksson \cite[Theorems~1 and 1A, Section~1.1]{Hen} takes
$a=1$, $q$ prime, $x=q^2$ and averages the pair sums over
cutoffs between $q^{1/4}$ and $2q^{1/4}$. The resulting lower
bound has order at least $\varphi(q)^2$. Under GRH this
contradicts the proposed uniform bound at $\eps=1/16$, which
would be
$O(\varphi(q)q^{1/4}(q^2)^{1/16})=O(q^{11/8})$. In a short interval at the cutoff,
many of the added phases point in nearly the same direction.
At the original radius $T$ in \eqref{eq:F} the Mellin transform
is already at most $X^{-1}$ in modulus throughout the strip.
At the shorter radius we will estimate the weighted errors
over families of zeros.
The size of the weight at the cutoff, as well as the location
of the cutoff, enters the error in Section~\ref{sec:zeros}.

With Gaussian weights on ordinates, Henriksson
\cite[Theorem~4]{Hen} gives a sufficient condition for
Elliott--Halberstam under GRH at the single scale
$\exp(\sqrt{\log X})$. In a different approach through
comparisons of prime counts, his condition in
\cite[Section~6]{Race} eventually omits every character
of any fixed order. Theorem~\ref{th:many} below will
exclude products of characters as well.

For comparison, Liu \cite[Theorems~1 and 3]{Liu} gives an
unconditional equivalence for a smoothed variance conjecture
at prime moduli $x^{1/B}\le q\le x$ for fixed $B\ge1$.
His form factor pairs zeros of the same $L$-function.
For the maximum over classes these terms play a different role.
We give both implications for an average over moduli, keep the
class with largest error and remove those same-character terms.
The route from \eqref{eq:pair} to \eqref{eq:EH} uses no
individual conjecture on progressions or zeros.

\section{Excluding products of small conductor}\label{sec:criterion}

If $\chi\bar\psi$ is principal, the pair has already been
removed in Theorem~\ref{th:pair}. What if this quotient comes
from a small divisor of the modulus? More generally one can
exclude a whole collection of products. For four characters
this step will include, for example, the relation
$\chi_1\chi_2=\chi_3\chi_4$. The intersections of such conditions
matter because their contribution is signed.

Write $\Omega(n)$ for the number of prime factors counted with
multiplicity, with $\Omega(1)=0$. Retain the conductors
\begin{equation}\label{eq:Q}
  \QQ=\{q:X^{1/2+d/4}<q\le Q,\quad
                 \Omega(\varphi(q))\le 2(\log L)^4\}.
\end{equation}
The lower cutoff allows us to use Bombieri--Vinogradov in the
range where most of the weight on the primes lies. The second
condition controls the number of times a subgroup can shrink.
It removes a set of moduli of reciprocal sum $O_A(L^{-A})$
for every $A$.

Fix an integer $r\ge1$ and real numbers $0<\alpha<\theta<1$.
Let $\Rr_q$ consist of the ordered $2r$-tuples of primitive
characters modulo $q$ such that
\begin{equation}\label{eq:relation}
    \cond\left(\prod_{j=1}^{2r}\chi_j^{u_j}\right)
                 >\frac Xq \exp(-L^\theta)
 \quad\text{for all }u\in\Z^{2r},\quad
                   0<\norm{u}_\infty\le\exp(L^\alpha).
\end{equation}
The product takes place in the character group modulo $q$,
and $\cond$ is its primitive conductor. In particular no
character can repeat, and a character of order at most
$\exp(L^\alpha)$ cannot occur at all, once $L$ is large in
terms of $b$ and $\theta$. A product and its inverse have
the same conductor. Write
\[
   z_\chi(a,t)=\overline{\chi(a)} Z_\chi(t),\qquad
   B_{\ch}(a,t)=\prod_{j=1}^r z_{\chi_j}(a,t)
                             \overline{z_{\chi_{r+j}}(a,t)} .
\]

\Needspace{9\baselineskip}
\begin{thm}\label{th:many}
For each fixed $r,\alpha,\theta$ as above,
\eqref{eq:EH} is equivalent to
\begin{equation}\label{eq:many}
  \max_{t\in\TT_B}
   \sum_{q\in\QQ}\frac1{\varphi(q)}
    \max_{(a,q)=1}\left|\sum_{\ch\in\Rr_q} B_{\ch}(a,t)\right|
                  \ll X^r L^{-A}
\end{equation}
for every $A,B>0$ and $0<b<1/4$. The implied constant may
depend on all the fixed parameters. Again a sequence of
$b$ tending to zero suffices.
\end{thm}

In both theorems a single test is a finite sum. At a fixed
$b$, the corresponding estimate for all $A,B$ is necessary
for \eqref{eq:EH} and implies the bound in \eqref{eq:EH},
with $\sup_{0\le u\le x}$ inside the sum over moduli, for
\begin{equation}\label{eq:level}
                         1-\delta<\frac{1-b}{1+d}.
\end{equation}
Indeed $(1-b)/(1+d)$ tends to one as $b\downarrow0$.
For a prescribed $\delta$ we first choose one $b$ with
\eqref{eq:level} and then let $L$ tend to infinity. No
estimate uniform in $b$ is needed.

\subsect{The size of the terms}
Absolute values can be taken separately at several stages
of the argument. Doing this for the individual products in
\eqref{eq:many} would be costly even though the zeros of each
character have already been summed with their phases.
We give a quantitative statement. Define
\[
  \mathbb M H=\frac1{Q^2}\sum_{Q/2<q\le Q}
                \sum_{\chi\bmod q}^* H(\chi),\qquad
  \widetilde Z_\chi(t)=e^{-ibLt}Z_\chi(t),\qquad
  \nu=\frac{\pi^2h}{1+h}.
\]
The star on a character sum means primitive characters.
The factor in $\widetilde Z$ removes the first phase
in \eqref{eq:line}, leaving all products $B_{\ch}$ unchanged.

\begin{thm}\label{th:mass}
Uniformly for real $|t|,|s|\le L^B$,
\begin{equation}\label{eq:cov}
 \mathbb M\big(\widetilde Z_\chi(t)
                    \overline{\widetilde Z_\chi(s)}\big)
 =\frac{3(1-b)}{16\zeta(2)^2\sqrt{\pi\nu}}\sqrt L
       \exp\big(-\nu L(t-s)^2/4\big)+O_{b,B}(1).
\end{equation}
At each such $t$, at least $c_b Q^2$ of the characters in
this sum satisfy $|Z_\chi(t)|\ge c_bL^{1/4}$ for some $c_b>0$
and sufficiently large $L$. For $r,\alpha,\theta$ as in
Theorem~\ref{th:many} and arbitrary reduced classes $a_q$,
\begin{equation}\label{eq:abs}
 \sum_{\substack{q\in\QQ\\ q>Q/2}}\frac1{\varphi(q)}
                \sum_{\ch\in\Rr_q}|B_{\ch}(a_q,t)|
                      \gg_{b,r} Q^{2r}L^{r/2}.
\end{equation}
For $r=1$ the left hand side is also $\ll_b Q^2\sqrt L$.
\end{thm}

The two factors in \eqref{eq:cov} refer to the same character.
Their mixed second moment has a Gaussian profile on the
scale $|t-s|\asymp L^{-1/2}$. The theorem makes no distributional
assertion about the values of $Z_\chi$. In \eqref{eq:abs} the
characters are distinct. Here $Q^{2r}/X^r=X^{r(1-2b)-o(1)}$.
This is the factor that has to be saved, even before asking
for any logarithmic gain. The characters with large values
may depend on $t$.

\subsect{Route through the proof}
There are two separate reasons for using an analytic weight.
On the line $\Re s=1$ we will need to divide by a weight on
the integers in order to recover a sharp cutoff. On
$\Re s=1/2$ we will use a square sum over characters. The
centres in the logarithm of the integer in these two calculations
differ by $\pi h L$. Section~\ref{sec:transform} locates both.

Sections~\ref{sec:integers} and \ref{sec:grid} transfer the
problem to weighted sums over primes. In the reverse direction
we divide by the weight near $Y$ and periodise a function of
$\log(n/Y)$. A finite interpolation also gives the entire
range of endpoints at one scale.
Sections~\ref{sec:zeros} and \ref{sec:moments} pass to zeros
at exact conductor and establish Theorem~\ref{th:pair}.
For Theorem~\ref{th:many} we will bound a sum subject to one
relation by averaging over a finite group. We then need a way
to pay for all the intersections without taking absolute values
of the individual character coefficients. This is the subject
of Sections~\ref{sec:group} and \ref{sec:exclusion}.

To prove Theorem~\ref{th:mass} we will need an estimate for
sums on primes whose length can exceed the conductor by a
factor $\exp(C\sqrt L)$. Theorem~\ref{th:als} below gives an
asymptotic formula uniform in the coefficients. Its proof in
Sections~\ref{sec:als} and \ref{sec:projections} can be read
independently. Section~\ref{sec:mass} then uses a shorter
prime sum to bound the number of large values from below.
Section~\ref{sec:width} treats the width of the window under
specified bounds on the transform.
Section~\ref{sec:short} then returns to the sums over zeros.
It gives a rule for discarding individual terms and proves
that the three main theorems hold in the shorter window
\eqref{eq:shortT}.

\section{A Mellin transform on three lines}\label{sec:transform}

We will divide by the weight near $Y$ and estimate its
square near $R$. For this we need the location and shape
of the mass on two different lines. A third line will
control the cost of a single integer in a progression.

The sine maps the two boundary lines of the critical strip to
the imaginary axis. In the middle it is real and positive.
More precisely, for $s=\sigma+iu$,
\begin{equation}\label{eq:sin}
  |1+h\sin(\pi s)|^2
  =1+2h\sin(\pi\sigma)\cosh(\pi u)
                    +h^2(\sin^2(\pi\sigma)+\sinh^2(\pi u)).
\end{equation}
At $\sigma=1$ the minimum modulus in the denominator of
\eqref{eq:F} is one. At $\sigma=1/2$ it is $1+h$. The
factor $e^{b(1-s)}$ supplies both normalisations.

For $0\le\sigma\le1$ and $|u|\ge T$ we have
\begin{equation}\label{eq:tails}
  |F(\sigma+iu)|\le X^{-1}\exp(-L(|u|-T)).
\end{equation}
Indeed, $(1+h)^2e<\sqrt{17}$. For $u\ge T$ the logarithmic
derivative of $(1+h^2\sinh^2(\pi u))^{1/2}$ is at least
$16\pi/17$. This proves \eqref{eq:tails} by \eqref{eq:sin}.

The denominator in \eqref{eq:F} has no zero even for
$-1/16\le\sigma\le 1+1/16$. For $u=0$ its real value is at
least $1-h$. A zero with $u\ne0$ would require
$\cos(\pi\sigma)=0$ and $\sin(\pi\sigma)=-1$.
For $y>0$ define
\begin{equation}\label{eq:inversion}
  W(y)=\frac{1}{2\pi}\int_{\R} F(\sigma+iu)y^{-\sigma-iu}\dd u,
       \qquad W_t(y)=y^{-it}W(y)
\end{equation}
on any of these lines. The integral is independent of
$\sigma$ by exponential decay as $|u|\to\infty$ at fixed
$h,L$. For $-1/25\le\sigma\le 1+1/100$, the shifts by $1/50$
in either direction still lie in the larger strip. Shifting
to the right for $v>0$ and to the left for $v<0$ gives
$e^{\sigma v}W(e^v)\ll_{b,L} e^{-|v|/50}$.
This integrable function of $v$ is the Fourier transform
of $F(\sigma+iu)/(2\pi)$ in the convention $e^{-iuv}$.
Fourier inversion at $\Im s-t$ gives
\[
             \int_0^\infty W_t(y)y^s\frac{\dd y}{y}=F(s-it)
\]
for every $s$ with $\Re s=\sigma$ in that closed interval.
The bound just used depends on $L$. We next give the
uniform estimates needed as $L$ tends to infinity.

\begin{lem}\label{lem:profiles}
For $\sigma=0,1/2,1$ use the constants
\[
\begin{array}{c|ccc}
 \sigma&0&1/2&1\\ \hline
 A_\sigma&X^b&1&1\\
 d_\sigma&-\pi h-b&-b&d .
\end{array}
\]
For all nonnegative integers $j,k$,
\begin{equation}\label{eq:profile}
 \abs{\left(\frac{\dd}{\dd v}\right)^k
                     (e^{\sigma v}W(e^v))}
   \ll_{b,j,k} A_\sigma L^{-(1+k)/2}
                     \left(1+\frac{|v-Ld_\sigma|}{\sqrt L}\right)^{-j}.
\end{equation}
Write $a_0=a_1=\pi^2h^2$, $a_{1/2}=\nu=\pi^2 h/(1+h)$.
Uniformly for real $w$, with $v=Ld_\sigma+w\sqrt L$,
\begin{equation}\label{eq:central}
    \frac{\sqrt L}{A_\sigma}\, e^{\sigma v}W(e^v)
      =\frac{e^{-w^2/(2a_\sigma)}}{\sqrt{2\pi a_\sigma}}
          +O_b(L^{-1/2}).
\end{equation}
At $\sigma=1/2$ the error is $O_b(L^{-1})$.
\end{lem}

\begin{proof}
Write $F(\sigma+iu)=A_\sigma e^{iLd_\sigma u}g_\sigma(u)^L$.
The three functions are
\[
    g_0(u)=\frac{e^{i\pi h u}}{1+i h\sinh(\pi u)},\qquad
    g_{1/2}(u)=\frac{1+h}{1+h\cosh(\pi u)},\qquad
    g_1(u)=\frac{e^{-i\pi h u}}{1-i h\sinh(\pi u)} .
\]
Each has modulus strictly less than one away from zero,
decays exponentially with all its derivatives and satisfies
\[
 \log g_\sigma(u)=-a_\sigma u^2/2+O_b(|u|^3)
\]
near zero, with the branch vanishing at zero. For
$\sigma=1/2$ the function is even and the error is $O_b(u^4)$.

In the variable $z=\sqrt L\,u$ the functions
$g_\sigma(z/\sqrt L)^L$ are bounded in Schwartz space as
$L\to\infty$. To see this on $|u|\le c_b$ for a sufficiently
small $c_b>0$, the first derivative in $z$ of
$L\log g_\sigma(z/\sqrt L)$ is $O_b(|z|)$ and all its higher
derivatives of fixed order are bounded. The exponential has
modulus at most $e^{-c'_b z^2}$ for some $c'_b>0$. On
$|u|\ge c_b$, each fixed number of differentiations leaves
at least $L-O(1)$ undifferentiated factors. Their moduli are
uniformly less than one and supply exponential decay at
infinity, absorbing all the polynomial factors.

In \eqref{eq:inversion} change variables to $z$. Up to the
factor $A_\sigma/(2\pi\sqrt L)$, the profile
$e^{\sigma v}W(e^v)$ is now the Fourier transform at
$(v-Ld_\sigma)/\sqrt L$ of this bounded family.
A derivative in $v$ multiplies the integrand by $-iz/\sqrt L$.
Integration by parts in $z$ then gives \eqref{eq:profile}. For $|z|\le L^{1/10}$ we can replace
$g_\sigma(z/\sqrt L)^L$ by $e^{-a_\sigma z^2/2}$ at a cost
of $O_b(L^{-1/2}|z|^3 e^{-a_\sigma z^2/2})$, or
$O_b(L^{-1}|z|^4e^{-a_\sigma z^2/2})$ in the even case.
Outside this range use the bounds in Schwartz space.
Fourier inversion of the Gaussian proves \eqref{eq:central}.
\end{proof}

The different centres in Lemma~\ref{lem:profiles} have a simple
consequence. For $j$ an integer and $\sigma=0,1/2,1$, set
\[
    M_{\sigma,j}=\sup_{j\le v\le j+1}e^{\sigma v}|W(e^v)|.
\]
For each fixed $k\ge0$,
\begin{equation}\label{eq:sumprofile}
   \sum_{j\in\Z}(1+L+|j|)^k M_{\sigma,j}
                          \ll_{b,k} L^k A_\sigma .
\end{equation}
On $|j-Ld_\sigma|\ge cL$ with fixed $c>0$ the right side can
be multiplied by $L^{-D}$ for any fixed $D$, with a change
of constant. Both facts follow by summing
\eqref{eq:profile} with sufficiently many powers of decay.

\section{Weighted sums over progressions}\label{sec:integers}

The pole at one fixes the main term of a weighted count.
Indeed, integrating $W_t(u/X)$ on the positive half-line
gives $XF(1-it)$. Subtract the share of one reduced class
and put
\begin{equation}\label{eq:D}
  D_q(a,t)=\sum_{n\equiv a\bmod q}\Lambda(n)W_t(n/X)
                    -\frac X{\varphi(q)}F(1-it).
\end{equation}
All sums over integers in progressions are over positive
integers. From now on constants may depend on $b$ and on the
other fixed parameters of the relevant assertion. In particular
$L^{O(1)}$ need not denote the same power at different occurrences.

For $1\le q\le Q$ we will need the elementary bound
\begin{equation}\label{eq:trivialD}
         \sup_{t\in\R}\max_{(a,q)=1}|D_q(a,t)|
                         \ll L^{O(1)}(X/q+X^b).
\end{equation}
For $j<\log(n/X)\le j+1$ count at most $O(Xe^j/q+1)$
integers and bound $\Lambda(n)$ by $O(1+L+|j|)$.
Use \eqref{eq:sumprofile} for $\sigma=1,0$, respectively,
for the two terms in the count. The main term satisfies
$|F(1-it)|\le 1$ and $q/\varphi(q)\ll\log(2q)$.
The argument gives absolute convergence and, more precisely,
\[
 \sum_{q\le Q}\max_{(a,q)=1}
   \left(\sum_{n\equiv a\bmod q}\Lambda(n)|W(n/X)|
          +\frac{\int_0^\infty |W(u/X)|\,\dd u}{\varphi(q)}
   \right)\ll_b X L^2.
\]
Indeed \eqref{eq:sumprofile} with $k=1$ gives
$O_b(L(X/q+X^b))$ for the discrete sum, and the integral
is $O_b(X)$ by \eqref{eq:profile} at $\sigma=1$.
Now use $Q X^b=X\exp(-L^{1/3})$.

For $1\le U\le Q$ consider the estimate
\begin{equation}\label{eq:weighted}
 \max_{t\in\TT_B}\sum_{q\le U}\max_{(a,q)=1}|D_q(a,t)|
                                      \ll_{A,B,b} X L^{-A}.
\end{equation}
Every use of this estimate as a condition asks for all $A,B>0$.

\begin{prop}\label{prop:forward}
Assumption \eqref{eq:EH} implies \eqref{eq:weighted} for $U=Q$.
For $U=X^{1/2+d/4}$ the estimate \eqref{eq:weighted} holds
unconditionally.
\end{prop}

\begin{proof}
Integrate by parts against $\Delta(Xe^v;q,a)$ in
\eqref{eq:D}. The derivative of $W_t(e^v)$ has modulus at most
\[
                  |t||W(e^v)|+|\partial_v W(e^v)|.
\]
For either $\sigma=0$ or $1$, the integral of this majorant
times $e^{\sigma v}$ is $O((1+|t|)A_\sigma)$ by
\eqref{eq:profile}. On $|v-Ld_\sigma|\ge cL$ we can gain
any power of $L$, for fixed $c>0$.

For $v\ge 2Ld/3$ set $u=Xe^v$. Then $Q\le u^{1-b}$ and
$\log u\ge L$. Under \eqref{eq:EH} with $\delta=b$, the sum of the
errors at $u$, maximised over classes, is $O_{b,D}(u L^{-D})$
for each $D$. There is no need to take a supremum over $u$
before integration.
For the smaller $U$, put $\eta=d/(12(1+2d/3))$. We have
\[
  U=X^{1/2+d/4}=(X^{1+2d/3})^{1/2-\eta}
                      \le u^{1/2-\eta}.
\]
Thus the Bombieri--Vinogradov theorem \cite{Bomb,Vino} gives
the same estimate up to $U$. We use the form for $\Lambda$
recalled in \cite[p.~1]{ST}. Vinogradov's Theorem~2
\cite[p.~903]{Vino} counts primes with weight one.
For the logarithmic cutoff see also
\cite[Theorem~17.1]{IK} and \cite[Theorem~17.1]{Ked}.
Integration with $\sigma=1$ suffices for both cases upon choosing
$D>A+B+2$.

For $v<2Ld/3$ use
\[
 \sum_{q\le U}\max_{(a,q)=1}|\Delta(u;q,a)|
                         \ll (u L+U)(1+L+|v|),
\]
by counting the integers and using
$\sum_{q\le Q}1/\varphi(q)\ll1+L$. The contribution from $u$
is negligible by \eqref{eq:profile} since
$|v-Ld|\ge Ld/3$. For the term in $U$ use $\sigma=0$ to
obtain $O(Q X^bL^{O_B(1)})$, which suffices.
The weight bounds also give the vanishing boundary terms.
\end{proof}

The margin in Proposition~\ref{prop:forward} comes from measuring
$U$ in powers of $X$ and the integer sums in the region of $Y$.
In particular its unconditional part does not advance the
classical level $1/2$ for the primes.

\section{Recovering an interval from a finite grid}\label{sec:grid}

\begin{prop}\label{prop:reverse}
At fixed $b$, estimate \eqref{eq:weighted} for $U=Q$ implies
the estimate
\[
  \sum_{q\le x^{1-\delta}}\max_{(a,q)=1}\sup_{0\le u\le x}
       |\Delta(u;q,a)|\ll_{b,\delta,A} x(\log x)^{-A}
\]
for each $A>0$ and every level \eqref{eq:level}.
\end{prop}

The distinction between maximum and supremum is real.
For $q=1$ and $0\le u<2$ the error is $-u$. At $u=2$ it
jumps to $\log 2-2$. Thus the supremum of its modulus on
$[0,2]$ is two and is never attained. Since the set of
moduli is finite, it suffices to prove a uniform estimate
for an arbitrary choice of endpoint and class at each
modulus. We give first a proof on dyadic intervals, then
a way to use just one $L$.

\begin{proof}
We first treat any interval in $(y/2,y]$, with $y$ large.
Choose $L$ to be the nearest integer to $\log y/(1+d)$, so
$|\log(y/Y)|\le (1+d)/2$. In the variable $w=\log(n/Y)$
the interval lies in a fixed compact set.

\subsect{The two edges}
Smooth its indicator by convolution with a nonnegative smooth
kernel of mass one and radius $L^{-D}$ in $w$, using a fixed
function dilated to this radius. Take $D>A+5$ and call the
smoothed function $g$. For each edge the difference is
supported on an interval of integers of length $O(YL^{-D})$.
Counting in progressions and treating the integral in the main
term as well, the total cost after summing over $q\le Q$ is
\[
              O(QL+Y L^{2-D})
\]
even with both endpoints chosen separately for every class and
modulus. We may assume $\supp g\subset[-3,3]$.

\subsect{The division}
The function
\[
       B_L(w)=\sqrt L\,e^{Ld+w}W(e^{Ld+w})
\]
is bounded away from zero on $[-4,4]$ for large $L$, by
\eqref{eq:central}. Its derivatives of each fixed order are
bounded by \eqref{eq:profile}. Form the smooth compactly
supported function
\[
                 f(w)=g(w)e^w/B_L(w)
\]
on this set, extended by zero. Then
\begin{equation}\label{eq:division}
              g(w)=\sqrt L\,(Y/X)\,W(e^{Ld+w})f(w).
\end{equation}
The translate by $Ld$ in the denominator is what keeps the
division bounded after this normalisation.

\subsect{The extra copies}
Periodise $f$ with period $2\pi L$. If we use the resulting
function $f_{\rm per}$ in \eqref{eq:division}, all extra copies
occur where $|w|\ge 2\pi L-3$. The sum of the absolute errors
in \eqref{eq:D} due to multiplying $W(n/X)$ by these extra
copies, before the factor $\sqrt L\,Y/X$, is
\begin{equation}\label{eq:copies}
                 \ll_E X L^{-E}+QX^bL^{O(1)}
\end{equation}
for each fixed $E$. In fact $f_{\rm per}$ is uniformly bounded,
also when the choice varies with the class. In the proof of
\eqref{eq:trivialD}, the term $Xe^j/q$ is now restricted to
$|j-Ld|\ge L$, so we may use the tail estimate following
\eqref{eq:sumprofile} at $\sigma=1$. The term counting one
integer costs at most its previous bound. The integral main
term is estimated with the same tail at $\sigma=1$.

\subsect{Fourier inversion}
Write $f_{\rm per}(w)=\sum_{j\in\Z} c_j e^{-ijw/L}$.
For every fixed integer $k\ge0$, integration by parts gives
\[
       |c_j|\ll_k L^{-1}(1+|j|L^{-1-D})^{-k}.
\]
The bound is independent of the endpoints. The phase from
replacing $w$ by $\log(n/X)-Ld$ has modulus one. Thus by
\eqref{eq:division} the smoothed discrepancy, apart from the
cost in \eqref{eq:copies}, is bounded by
\[
      \sqrt L\,(Y/X)\sum_j |c_j|\,|D_q(a,j/L)|.
\]
The identity holds for the integral main terms as well,
using the substitution $n=Xe^v$ in the corresponding real
integral. Take $B=D+2$. The terms with $|j|>L^{B+1}$
are negligible after summing over moduli by
\eqref{eq:trivialD} and a sufficiently large $k$. For the
remaining terms, first replace $|c_j|$ by its common majorant,
which has total mass $O(L^D)$. Then use \eqref{eq:weighted}
at each $t=j/L$ with the exponent of saving increased by
$D+2$. This uses the estimate at one common height at a time.
Moving the maximum over $j$ inside the sum over $q$ would
also be possible at the cost of the grid size, absorbed by a
further increase in the exponent. We obtain
\begin{equation}\label{eq:dyad}
 \sum_{q\le Q}\max_{(a,q)=1}\ \sup_{y/2\le u\le v\le y}
                |\Delta(v;q,a)-\Delta(u;q,a)|\ll Y L^{-A}.
\end{equation}

Finally take $y=x2^{-j}$ for nonnegative integers $j$ down
to $x(\log x)^{-A-6}$. The strict inequality \eqref{eq:level}
ensures $x^{1-\delta}\le Q$ on each of these scales when $x$
is sufficiently large. Sum \eqref{eq:dyad} and use the trivial
count below the last scale. This proves the proposition.
\end{proof}

\subsect{One scale and a finite interpolation}
There is enough room to recover all of $[0,x]$ at the same
scale. Choose $L=\lfloor\log x/(1+d)\rfloor$, so
$Y\le x<e^2Y$ and $x^{1-\delta}\le Q$ for large $x$.
This time \eqref{eq:central} bounds $|B_L(w)|$ below by a
positive constant depending only on $b$ throughout
$[-\sqrt L,2]$. Indeed $w/\sqrt L$ stays in a fixed compact
interval on which the limiting Gaussian is positive.

Take $D>A+5$ as before and write $r(v)=\min(1,\max(0,v))$.
For the chosen endpoint $0\le u\le x$ put
\[
 g(w)=r(w+\sqrt L)\,r\big(L^D(u/Y-e^w)\big).
\]
With $w=\log(n/Y)$, the first factor discards only
$n\le Y e^{1-\sqrt L}$. The second differs from the sharp
upper cutoff only within $Y L^{-D}$ of $u$. This also works
if the two transition intervals overlap. Their total cost
is again $O(QL+Y L^{2-D})$, as in the first proof. With
$f=g e^w/B_L$ on this support and zero elsewhere, we have
\eqref{eq:division}, $\norm f_\infty\ll_b1$ and a Lipschitz
constant $O_b(L^D)$, by \eqref{eq:profile}.

Extend $f$ from $[-\pi L,\pi L)$ by periodicity. The extension
has the same bounds since $f$ vanishes near each end.
For a positive integer $M$, put $w_k=2\pi Lk/M$ and set
\[
 K_k(w)=\frac{1}{M^2}
       \left|\sum_{m=0}^{M-1}e^{im(w-w_k)/L}\right|^2,\qquad
 p(w)=\sum_{k=0}^{M-1} f(w_k)K_k(w).
\]
Orthogonality gives $\sum_k K_k(w)=1$. By the geometric
sum formula,
\[
 \sum_k K_k(w)\,|e^{iw/L}-e^{iw_k/L}|^2\le 4/M .
\]
On the circle of circumference $2\pi L$, the distance
between $w$ and $w_k$ is at most $\pi L/2$ times the
corresponding chord on the unit circle. Hence Cauchy's
inequality gives $\norm{p-f}_\infty\ll_b L^{D+1}/\sqrt M$ on
the circle.

Take $B=2(A+D+5)$ and $M=\lceil L^B\rceil$.
On $|w|\le L$ the cost of the approximation, summed over
moduli, is at most a constant times
\[
  \sqrt L\,(Y/X)\,X L^2\,L^{D+1}/\sqrt M\ll Y L^{-A},
\]
by the absolute bound following \eqref{eq:trivialD}.
For $|w|>L$ we have $g=0$ and $|p|\le\norm f_\infty$.
The proof of \eqref{eq:copies} applies with $|j-Ld|\ge L-1$.
Finally $p$ has frequencies $j/L$ with $|j|<M$, all in
$\TT_B$, and each coefficient is bounded by $\norm f_\infty$.
Replace each coefficient by this uniform bound and apply
\eqref{eq:weighted} at each frequency with exponent $A+B+2$.
This pays for $M\sqrt L$ and proves the proposition without
summing over scales.

\section{Returning to the primitive conductor}\label{sec:zeros}

The weighted error involves every character modulo $q$,
whereas our criterion uses only those of conductor exactly
$q$. We first give the formula for a primitive character
and then invert the sum over conductors.

For a primitive character $\chi\bmod q$ we use the completed
Dirichlet $L$-function with gamma factor
$(q/\pi)^{(s+\kappa)/2}\Gamma((s+\kappa)/2)$, where
$\chi(-1)=(-1)^\kappa$. We include the conductor one, with its
usual poles. Write $\sum^*$ for a sum over primitive characters.

\begin{lem}\label{lem:explicit}
Uniformly for $q\le Q$, primitive $\chi\bmod q$ and $|t|\le L^B$,
\begin{equation}\label{eq:explicit}
 \sum_{n\ge1}\Lambda(n)\chi(n)W_t(n/X)=
   \one_{q=1} X F(1-it)-\sqrt X\,Z_\chi(t)
                             +O(X^b L^{O(1)}).
\end{equation}
\end{lem}

\begin{proof}
Integrate $-L'(s,\chi)/L(s,\chi)$ against
$X^s F(s-it)$ with the factor $1/(2\pi i)$, starting on
$\Re s=1+1/100$, where the series is still absolutely
convergent. Shift to $\Re s=-a$, $a=1/25$.

We recall the standard facts used to justify the shift
\cite[Chapter~5]{IK}. In each unit interval about $v$ there
are $O(\log(2q(2+|v|)))$ nontrivial zeros, counted with
multiplicity. For large positive heights see also
\cite[Lemma~10.3]{Ked}. For negative heights we may
conjugate the character. On bounded strips at large $|v|$,
the logarithmic derivative is the sum of
$1/(s-\rho)$ over zeros with $|\gamma-v|\le1$, up to an error
of this same order. For the latter assertion one can subtract
the logarithmic derivative of the completed function at $2+iv$
from that at $s$. In the Hadamard product the distant terms are
then $O((1+|\gamma-v|)^{-2})$ each. The local count itself
follows by taking the real part of the logarithmic derivative
at $2+iv$, using Stirling and the absolutely convergent Dirichlet
series. At conductor one we multiply the completed zeta
function by $s(s-1)$ to remove its poles. For a primitive
nonprincipal character no such factor is needed. The real constant
in the partial fractions expansion of its logarithmic derivative
vanishes by the functional equation. Indeed, on $\Re s=1/2$
away from zeros the logarithmic derivative is purely imaginary
and the real parts of $1/(s-\rho)$ cancel under
$\rho\mapsto1-\bar\rho$. At $2+iv$ the real parts are positive
and bounded below on $|\gamma-v|\le1$. Thus the horizontal segments can be taken at ordinates
a distance $\gg1/\log(2q(2+|v|))$ from all nearby zeros,
and their contributions tend to zero. On the new vertical
line the functional equation and absolute convergence at
$1+a$ bound the logarithmic derivative by
$O_a(\log(2q(2+|\Im s|)))$.

By completing the square in $\cosh(\pi u)$ in \eqref{eq:sin},
\[
       |1+h\sin(\pi(-a+iu))|^2
                          \ge (1-h^2)\cos^2(\pi a).
\]
Consequently the power of $X$ on this line is bounded by
\[
  -a+(1+a)b-\tfrac12\log(1-h^2)-\log\cos(\pi a)<b.
\]
Indeed $a(1-b)>3/100$, $-\tfrac12\log(1-h^2)<1/100$ since
$h<0.134$, and $-\log\cos(\pi a)<9/1000$. This bound suffices on a compact
interval of $u=\Im s-t$ depending on $b$. Outside a
sufficiently large such interval, the denominator grows
exponentially in $|u|$. This bounds the new integral by
$O(X^bL^{O(1)})$.

The pole at one gives the first term in \eqref{eq:explicit}.
A primitive even character of conductor greater than one
has a simple zero at zero. Indeed the completed function is
nonzero there by reflection from one, and the gamma factor
has a simple pole. For odd characters and for $\zeta$ there
is no zero at zero. Thus the residue at the origin, when
present, has modulus at most $X^b$ by \eqref{eq:sin}. The nontrivial zeros enter
with a minus sign.
To see the cost of the cutoff, group the discarded zeros
according to $j<|\gamma-t|-T\le j+1$ for integers $j\ge0$.
The bound $|X^\rho|\le X$ cancels the factor $X^{-1}$ in
\eqref{eq:tails}. Hence their total contribution is at most
\[
  \ll_b\sum_{j\ge0} e^{-Lj}\log\big(2q(2+|t|+T+j)\big)
                 \ll_{b,B} L .
\]
This proves the lemma, with every zero on an endpoint
retained at its full multiplicity.
\end{proof}

\subsect{Induced characters}
Define
\[
 P_q(a,t)=\sum_{\chi\bmod q}^*\overline{\chi(a)} Z_\chi(t),
       \qquad U_q(a,t)=\sum_{d'\mid q}P_{d'}(a,t).
\]
When a character is lifted to a multiple of its conductor,
some terms on powers of primes dividing the new modulus may
be lost. For each such prime the logarithms are spaced by at
least $\log 2$. By \eqref{eq:sumprofile} at $\sigma=0$ the cost
per prime in the left side of \eqref{eq:explicit} is
$O(X^b L)$. There are $O(L)$ primes to consider. Every
primitive character whose conductor divides $q$ induces exactly
one character modulo $q$. By orthogonality and
Lemma~\ref{lem:explicit},
\begin{equation}\label{eq:U}
      D_q(a,t)=-\frac{\sqrt X}{\varphi(q)}U_q(a,t)
                     +O(X^bL^{O(1)}) .
\end{equation}
The main term from the primitive character of conductor one
cancels the integral in \eqref{eq:D}. The errors in \eqref{eq:U}
sum to $O(QX^bL^{O(1)})$, admissible by \eqref{eq:parameters}.

Write $\|P_q(t)\|_\infty=\max_{(a,q)=1}|P_q(a,t)|$ and similarly
for $U_q$. By \eqref{eq:trivialD} and \eqref{eq:U},
\begin{equation}\label{eq:trivialP}
     \|U_q(t)\|_\infty\ll\sqrt X L^{O(1)},\qquad
     \|P_q(t)\|_\infty\ll \tau(q)\sqrt X L^{O(1)}
                                \quad (q\le Q,\ |t|\le L^B).
\end{equation}
For the second bound, first fix $a$. A reduced class
restricts to a reduced class at each divisor, so M\"obius
inversion gives
\[
       P_q(a,t)=\sum_{l\mid q}\mu(q/l)\,U_l(a\bmod l,t).
\]
We may now take the maximum.

The identity $k/\varphi(k)=\sum_{d\mid k}\mu(d)^2/\varphi(d)$
gives
\[
  \sum_{k\le Q}\frac{1}{\varphi(k)}
   \le (1+\log Q)\prod_p\left(1+\frac1{p(p-1)}\right)
   \ll L.
\]
Since $\varphi(jk)\ge\varphi(j)\varphi(k)$, summing the divisor
relation or its inverse costs at most $O(L)$ in the norm
with weights $1/\varphi(q)$. In fact, for either transformation
the triangle inequality gives the same majorant, of the form
\[
 \sum_{lk\le U}\frac{H_l}{\varphi(lk)}
 \le \sum_{l\le U}\frac{H_l}{\varphi(l)}
                  \sum_{k\le U}\frac1{\varphi(k)}
 \qquad(H_l\ge0).
\]
Thus for any initial interval
$q\le U\le Q$, the condition \eqref{eq:weighted} is
equivalent to
\begin{equation}\label{eq:primitive}
      \max_{t\in\TT_B}
      \sum_{q\le U}\frac{\|P_q(t)\|_\infty}{\varphi(q)}
                  \ll \sqrt X L^{-A}\qquad(A,B>0).
\end{equation}

\section{The complete moment and the diagonal}\label{sec:moments}

It will be convenient to move between fixed positive integral
moments. For every fixed $k\ge1$ we have
\begin{equation}\label{eq:divisor}
              \sum_{q\le Q}\frac{\tau(q)^k}{\varphi(q)}
                                     \ll_k L^{O_k(1)} .
\end{equation}
Indeed $q/\varphi(q)\le\tau(q)$, and
$\tau(q)^{k+1}\le d_{2^{k+1}}(q)$, where $d_j$ counts ordered
factorisations into $j$ positive integers. For a prime power
the inequality follows by recording, for a list of $k+1$
divisors, which of them contain each successive copy of the
prime. The counts for the $2^{k+1}$ subsets recover the list.
The harmonic sum for $d_j$ is at most $(1+\log Q)^j$.

One can also get the same exponent without introducing
$d_j$. Set $H_k(Q)=\sum_{n\le Q}\tau(n)^k/n$.
Expanding one factor $\tau(n)$ and using
$\tau(uv)\le\tau(u)\tau(v)$ gives
\[
 H_{k+1}(Q)=\sum_{uv\le Q}\frac{\tau(uv)^k}{uv}
              \le H_k(Q)^2 .
\]
Thus the left side of \eqref{eq:divisor} is at most
$H_{k+1}(Q)\le(1+\log Q)^{2^{k+1}}$.

\begin{lem}\label{lem:moments}
For each fixed integer $r\ge1$, condition \eqref{eq:primitive}
is equivalent to
\begin{equation}\label{eq:complete}
  \max_{t\in\TT_B}
    \sum_{q\le U}\frac{\|P_q(t)\|_\infty^{2r}}{\varphi(q)}
                               \ll X^r L^{-A}\qquad(A,B>0).
\end{equation}
The same holds on any subset of the moduli in both conditions.
\end{lem}
\begin{proof}
With weight $1/\varphi(q)$ the measure of the domain is $O(L)$.
Put $p_q=\|P_q(t)\|_\infty/\sqrt X$. Every fixed positive
integral moment of $p_q$ is bounded by a fixed power of $L$,
by \eqref{eq:trivialP} and \eqref{eq:divisor}. Cauchy applied
to $p_q^{1/2}p_q^{2r-1/2}$ bounds the moment of order $2r$
in terms of the first and the moment of order $4r-1$. The
reverse implication is H\"older's inequality. All these
calculations hold at a common $t$.
\end{proof}

We next establish the estimate that accounts for the second
normalisation of $F$. Put
\[
           V_q(t)^2=\sum_{\chi\bmod q}^* |Z_\chi(t)|^2.
\]

\begin{lem}\label{lem:sieve}
For $1\le U\le Q$ and $|t|\le L^B$,
\begin{equation}\label{eq:sieve}
       \sum_{U<q\le \min(2U,Q)}
             \frac{V_q(t)^2}{\varphi(q)}
                              \ll (U+X/U)L^{O(1)} .
\end{equation}
\end{lem}

\begin{proof}
There is no principal character of conductor greater than one.
By Lemma~\ref{lem:explicit}, it suffices to treat the character
sums with coefficients
\[
             a_n=X^{-1/2}\Lambda(n) W_t(n/X).
\]
The errors cost $O(U X^{2b-1}L^{O(1)})$ in the squared norm.
Use the multiplicative large sieve
\cite[Theorem~7.13]{IK}, also stated in \cite[(1.4)--(1.5)]{CIS}. For coefficients
$c_n$ on any interval of $N$ consecutive integers it gives
\[
 \sum_{q\le 2U}\frac q{\varphi(q)}
    \sum_{\chi\bmod q}^{*}\abs{\sum_n c_n\chi(n)}^2
       \ll (U^2+N)\sum_n |c_n|^2 .
\]
Apply it on
$Xe^j<n\le Xe^{j+1}$ for $j\in\Z$. On a nonempty interval
the squared norm with the weights of \eqref{eq:sieve} is at most
\[
   \ll \frac{U^2+Xe^j}{U}\sum_{Xe^j<n\le Xe^{j+1}}|a_n|^2
   \ll (1+L+|j|)^2
        \left(U M_{1/2,j}^2+\frac XU M_{1,j}^2\right).
\]
In the first inequality the usual weight $q/\varphi(q)$
has been divided by $U$. In the second one we counted
$O(Xe^j)$ integers and used $e^j|W|^2$ and $e^{2j}|W|^2$
on the respective terms. Sum the square roots by the triangle
inequality. By \eqref{eq:sumprofile} with $k=1$ the result
is $\ll_b L(\sqrt U+\sqrt{X/U})$. The previous error in the
squared norm is $o(U)$ since $2b<1$. This proves
\eqref{eq:sieve} with exponent two on $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pair}]
The preceding propositions and Lemma~\ref{lem:moments} give
both directions with \eqref{eq:complete} at $r=1$, $U=Q$.
The reverse implication at fixed $b$ gives \eqref{eq:level}.
We have to remove $V_q(t)^2$ from the expansion of the square.
For $q>X^{1/2+d/4}$, summing \eqref{eq:sieve} over dyadic
intervals costs $O(Q L^{O(1)})$ since $U\gg\sqrt X$.
On smaller moduli Parseval gives
\[
      V_q(t)^2=\frac1{\varphi(q)}
               \sum_{a\bmod q}^{*}|P_q(a,t)|^2
                         \le\|P_q(t)\|_\infty^2 ,
\]
where the star on $a$ means reduced classes.
Proposition~\ref{prop:forward}, \eqref{eq:primitive} and
Lemma~\ref{lem:moments} give \eqref{eq:complete} on this
range unconditionally. The full diagonal is therefore
$O_A(X L^{-A})$ after weighted summation, uniformly on
$\TT_B$. The pair sum at $a$ is $|P_q(a,t)|^2-V_q(t)^2$.
The triangle inequality in both directions gives
\[
 \left|\max_a\left||P_q(a,t)|^2-V_q(t)^2\right|
                   -\|P_q(t)\|_\infty^2\right|\le V_q(t)^2 .
\]
The two maxima need not occur at the same class. The bound
for the diagonal now proves both implications.
\end{proof}

The remaining sum over distinct characters need not be positive.
Its dependence on the class is essential. For example, averaging
this sum over the reduced classes before taking the absolute
value would give zero identically.

\section{A sum over a union of cosets}\label{sec:group}

For higher moments a direct count of tuples satisfying a
relation can be too expensive. Consider the constraint
$\chi_1\chi_2=\chi_3\chi_4$. If the four factors are copies
of a single Fourier sum $f$ and its conjugate, this constraint
extracts the mean of $|f|^4$. Bounding two factors by the
maximum of $|f|$ still leaves a second moment. Counting the
tuples first would have discarded this information.

We give a finite group estimate that survives simultaneous
constraints. Only a second moment in one coordinate will be
needed. For a finite abelian group $G$ write $g=|G|$ and
$\widehat G$ for its dual.

\begin{lem}\label{lem:coset}
Let $s\ge1$, let $P,V,D\ge0$ and let $a_j$ be functions on
$\widehat G$ with
\[
  \max_{x\in G}\abs{\sum_\chi a_j(\chi)\chi(x)}\le P,\qquad
                   \sum_\chi|a_j(\chi)|^2\le V^2
                            \quad (1\le j\le s).
\]
Let $E$ be a union of $J\ge1$ cosets of subgroups of
$\widehat G^s$. For each coset suppose that there is a
coordinate with at most $D$ choices when the other coordinates
are fixed. The coordinate may depend on the coset. Then
\begin{equation}\label{eq:coset}
  \abs{\sum_{\ch\in E}\prod_{j=1}^s a_j(\chi_j)}
      \le \left(\sum_{k=0}^{s\Omega(g)}\binom Jk\right)
                              P^{s-1}\sqrt D\,V .
\end{equation}
For a single coset the factor in parentheses may be omitted.
\end{lem}

\begin{proof}
For a single coset $\xi K$, put $H=\widehat G^s/K$, let
$\pi$ be the quotient map and write $\pi_j:\widehat G\to H$
for its restriction to coordinate $j$. For $\psi\in\widehat H$ put
\[
                 A_j(\psi)=\sum_{\chi}a_j(\chi)\psi(\pi_j(\chi)).
\]
By orthogonality the sum on this coset equals
\[
           \frac1{|H|}\sum_{\psi\in\widehat H}
                   \overline{\psi(\pi(\xi))}\prod_{j=1}^s A_j(\psi).
\]
We have $|A_j(\psi)|\le P$, since each character of $\widehat G$
is evaluation at an element of $G$. Choose the coordinate $i$
in the hypothesis. Each nonempty fibre of $\pi_i$ has size
$|\ker\pi_i|$, which is at most $D$ by taking a point of the
coset and varying only its $i$th coordinate. In fact, for
fixed values of the other coordinates, the remaining equation
is $\pi_i(\chi_i)=y$ for a single $y\in H$.
Parseval on $H$
and Cauchy in the fibres give
\[
 \frac1{|H|}\sum_{\psi\in\widehat H}|A_i(\psi)|^2
       =\sum_{y\in H}\abs{\sum_{\pi_i(\chi)=y}a_i(\chi)}^2
       \le D V^2 .
\]
Bound the other $s-1$ factors by $P$ and apply Cauchy in
$\psi$ to prove the single-coset bound.

For the union, start with the whole group and process a list
of cosets to be avoided in a fixed order. Suppose the current
coset is $C$ and the next one to be avoided is $A$.
If $C\subset A$ the term is zero. If they are disjoint, pass
to the next item. Otherwise replace the term by the difference
of the terms for $C$ and $C\cap A$, each with the remaining
list. Every intersection in this last step is a coset of a
strictly smaller subgroup whose order divides the preceding
order. Thus any path makes at most $\Omega(g^s)=s\Omega(g)$
such intersection choices. Their positions determine the path.
For a path with $k$ choices, record the corresponding
$k$ indices in the original list. At any other index there
is at most one way to continue without an intersection.
This accounts for the binomial coefficient, including when
several lists of indices give the same coset.

To sum over the union, subtract the resulting complement
from the full group. If none of the forbidden cosets is the
whole group, the term corresponding to no intersection cancels.
Every surviving coset is contained in at least one of the
original cosets, so the single-coset bound applies. The number
of terms is at most the sum in \eqref{eq:coset}. If a forbidden
coset is the whole group we can apply the single-coset bound
directly.
\end{proof}

The proof permits a different subgroup for every condition and
does not require the conditions to be independent. In
particular, no estimate for a sum over a full row of the
excluded tuples is needed.

\section{Removing the character relations}\label{sec:exclusion}

\subsect{The moduli}
First we justify the bound on the exceptional set in
\eqref{eq:Q}. By an Euler product and Mertens' estimate,
\[
       \sum_{n\le X}\frac{(3/2)^{\Omega(n)}}n
                     \le\prod_{p\le X}(1-3/(2p))^{-1}\ll L^{3/2}.
\]
Put $w=(\log L)^2$ and let $E$ be the set of positive
integers $n\le X$ with $\Omega(n)>w$. Then
\[
       \sum_{n\in E}\frac1n\ll L^{3/2}(2/3)^w.
\]
For $q\le X$ outside $E$,
\[
   \Omega(\varphi(q))\le\Omega(q)+\sum_{p\mid q}\Omega(p-1).
\]
If every $p\mid q$ has $p-1\notin E$, the last bound is
at most $w+w^2\le2w^2$. The remaining $q$ have reciprocal
sum at most
\[
  \sum_{\substack{p\le X\\p-1\in E}}\frac1p
        \sum_{m\le X/p}\frac1m
  \le (1+L)\sum_{n\in E}\frac1n\ll_A L^{-A}.
\]
By Cauchy, \eqref{eq:divisor} and
\eqref{eq:trivialP}, the complete moment on either exceptional
set is $O_A(X^r L^{-A})$ after summing with weight
$1/\varphi(q)$.

\subsect{The subgroups}
Fix $q\in\QQ$. Apply Lemma~\ref{lem:coset} with
$G=(\Z/q\Z)^\times$ and $s=2r$. Put
\[
           D_0=(X/q)e^{-L^\theta},\qquad J_0=e^{L^\alpha}.
\]
For each $u$ in \eqref{eq:relation} and each $l\mid q$
with $l\le D_0$, the condition that $\prod_j\chi_j^{u_j}$
be induced from $l$ defines a subgroup of $\widehat G^{2r}$.
Their union is exactly the set where \eqref{eq:relation}
fails, before imposing primitivity.

In any coordinate with $u_j\ne0$, keeping the others fixed,
there are at most
\[
        \varphi(l)\, |u_j|^{\Omega(\varphi(q))}
             \le D_0 J_0^{2(\log L)^4}=:D
\]
choices. Indeed reduction of the units modulo $q$ to the
units modulo $l$ is onto, so the target subgroup has
$\varphi(l)$ members. Each nonempty fibre of the power
map is a translate of its kernel. A power map with nonzero exponent $k$ on a finite
abelian group of order $g$ has kernel of size at most
$|k|^{\Omega(g)}$, by using cyclic factors of order at
least two. The number of subgroups in the union is at most
\[
                         J=\tau(q)(2\lfloor J_0\rfloor+1)^{2r}.
\]
Since $\Omega(q)\le1+\Omega(\varphi(q))$, we have
$\log\tau(q)=O((\log L)^4)$. In particular
\begin{equation}\label{eq:expense}
 \left(\sum_{k=0}^{2r\Omega(\varphi(q))}\binom Jk\right)
          \sqrt D
       \le \sqrt{X/q}\exp\left(-\tfrac12 L^\theta
                                +O_r(L^\alpha(\log L)^4)\right).
\end{equation}
Indeed for $m=2r\Omega(\varphi(q))$ the binomial sum
is bounded by $(1+J)^m$. An increasing list of at most
$m$ indices can be padded with zeros to length $m$. Its
logarithmic cost is
\[
 m\log(1+J)\ll_r (\log L)^4
             \big(L^\alpha+(\log L)^4\big)
           \ll_{r,\alpha} L^\alpha(\log L)^4 .
\]
This bound also covers a list shorter than $J$. Since
$\alpha<\theta$, the error in the exponent in
\eqref{eq:expense} is $o(L^\theta)$.

\subsect{The contribution at a fixed height}
In the first $r$ coordinates take the coefficient
$z_\chi(a,t)$ if $\chi$ is primitive, zero otherwise.
In the last $r$ take its conjugate. For every coordinate the
Fourier maximum in Lemma~\ref{lem:coset} is $\|P_q(t)\|_\infty$.
Indeed a twist $\chi(x)$ just changes the reduced class,
with the inverse change for a conjugate. The second norm
is $V_q(t)$. Use \eqref{eq:expense}, Lemma~\ref{lem:coset}
and \eqref{eq:trivialP} to obtain, uniformly in $a,t$ in
the required range,
\begin{equation}\label{eq:point}
 \abs{|P_q(a,t)|^{2r}-
                 \sum_{\ch\in\Rr_q}B_{\ch}(a,t)}
       \ll X^{r-1/2}\sqrt{X/q}\, e^{-L^\theta/3} V_q(t).
\end{equation}
Every fixed power of $\tau(q)$ or $L$ arising here is
absorbed by \eqref{eq:expense} on $\QQ$.

For $q\in\QQ$ in a dyadic interval $(U,2U]$ we have
$U\gg\sqrt X$. Cauchy and Lemma~\ref{lem:sieve} give
\[
       \sum_{\substack{q\in\QQ\\ U<q\le 2U}}
                   \frac{V_q(t)}{\varphi(q)}
                           \ll\sqrt U L^{O(1)}.
\]
The factor $\sqrt{X/q}$ in \eqref{eq:point} is at most
$\sqrt{X/U}$. The powers of $U$ therefore cancel.
After summing over $O(L)$ intervals the absolute error is
$O_A(X^r L^{-A})$ for each $A$.

One may also sum \eqref{eq:point} without Cauchy's
inequality. Indeed, $v\le 1+v^2$ for $v\ge0$, so that
\[
  \sum_{q\in\QQ}\frac{V_q(t)}{\sqrt q\,\varphi(q)}
   \le \sum_{q\le Q}\frac1{\varphi(q)}
      +\sum_{q\in\QQ}\frac{V_q(t)^2}{q\varphi(q)}.
\]
The first term is $O(L)$ as in Section~\ref{sec:zeros}.
In the second, each interval $(U,2U]$ costs $O_b(L^2)$
by the proof of Lemma~\ref{lem:sieve} since $U\gg\sqrt X$.
Multiplication by
$X^r e^{-L^\theta/3}$ gives the same saving.

\begin{proof}[Proof of Theorem~\ref{th:many}]
By Lemma~\ref{lem:moments} and the preceding estimates for
the exceptional moduli, it suffices to compare the complete
moment on $\QQ$ with \eqref{eq:many}. The smaller conductors
$q\le X^{1/2+d/4}$ satisfy the complete moment estimate by
Proposition~\ref{prop:forward} and \eqref{eq:primitive}.
Apply \eqref{eq:point} with the summation just proved,
using the uniformity in $a$ before taking the maximum.
This proves the equivalence and the assertion at the fixed
level \eqref{eq:level}.
\end{proof}

\section{A large sieve formula on the primes}\label{sec:als}

In this and the next section $Q$ is any sufficiently large
real number. A sum of length $N$ much smaller than $Q$ has
a nearly diagonal second moment over primitive characters of
conductors near $Q$. At $N=Q$ a count of the off-diagonal
terms by absolute values ceases to give this conclusion.
We will use the support on primes to go through this transition.

\begin{thm}\label{th:als}
For $1\le N\le Q^{1.001}$ and arbitrary complex $a_p$ on
the primes $p\le N$,
\begin{align}
 &\sum_{Q/2<q\le Q}\sum_{\chi\bmod q}^*
             \abs{\sum_{p\le N}a_p\chi(p)}^2 \notag\\
 &\quad=\sum_{p\le N}|a_p|^2
             \sum_{\substack{Q/2<q\le Q\\p\nmid q}}\varphi^*(q)
       +O\left(Q^2\frac{\log(2+N/Q)}{\log Q}
                         \sum_{p\le N}|a_p|^2\right),\label{eq:als}
\end{align}
where $\varphi^*(q)$ counts primitive characters modulo $q$.
The implied constant is absolute.
\end{thm}

The error is $o(Q^2\sum |a_p|^2)$ for $N\le Q^{1+o(1)}$.
The purpose of the exponent $1.001$ is to give a definite
range for the intermediate parameters. The diagonal satisfies
\begin{equation}\label{eq:diagonal}
 Q^{-2}\sum_{\substack{Q/2<q\le Q\\ p\nmid q}}\varphi^*(q)
     =\frac{3}{8\zeta(2)^2}
             +O\left(\frac1p+\frac{\log^2 Q}{Q}\right).
\end{equation}
Indeed, use $\varphi^*=\mu*\varphi$ to write
$\varphi^*(q)=q\sum_{d\mid q}(\mu*\mu)(d)/d$.
For $1\le d\le Q$ the sum of the corresponding multipliers
in the conductor interval is
\[
  \sum_{Q/(2d)<m\le Q/d}m=\frac{3Q^2}{8d^2}+O(Q/d).
\]
The main term uses
$\sum_{d\ge1}(\mu*\mu)(d)/d^2=1/\zeta(2)^2$.
Since $|(\mu*\mu)(d)|\le\tau(d)$, the tail and the errors
in this calculation cost $O(Q\log^2 Q)$ in total, by
$\sum_{d\le y}\tau(d)\ll y\log(2y)$ and partial summation.
Omitting the multiples
of $p$ costs $O(Q^2/p)$ before division by $Q^2$.

\subsect{Comparison with the asymptotic large sieve}
Conrey, Iwaniec and Soundararajan \cite[Theorems~2.2--2.4]{CIS}
give asymptotic formulas with a smooth modulus weight. Their
Theorem~2.2 allows general coefficients subject to size
conditions at length $\le Q^{1-\eps}$. Their longer ranges
use additional structure. In the additive large sieve,
Ramar\'e \cite[Theorems~1.2 and 10.2]{Ram} separates a diagonal
from integrals about fractions of small denominator, with a
refinement on primes. Our argument also uses a change of
divisor and the effect of prime support near these fractions.
Here we use the sharp interval of primitive conductors.
We approximate the entire off-diagonal matrix by its
compression to short lists of additive phases on blocks.
To obtain the logarithm in \eqref{eq:als} we will change
the blocks and the lists together.

\subsect{Removing small primes}
Use the Euclidean norm on vectors and the induced operator
norm on matrices. By M\"obius inversion of character
orthogonality the matrix of the form on the left of
\eqref{eq:als} has entries, at primes $m,n$,
\begin{equation}\label{eq:exactkernel}
       \sum_{\substack{Q/2<kd\le Q\\ (kd,mn)=1}}
                  \mu(k)\varphi(d)\,\one_{d\mid m-n}.
\end{equation}
Its diagonal is the one in \eqref{eq:als}. Off the diagonal
the entries are at most $Q\tau(|m-n|)$ in absolute value,
by counting $k$ for each $d$. Thus the part off the diagonal
with $\min(m,n)\le Q^{2/3}$ has norm at most
\[
           2Q^{1+o(1)}(Q^{2/3}N)^{1/2}\ll Q^{1.9}
\]
by the sum of squares of the entries.

For distinct primes above $Q^{2/3}$, we may drop
$(kd,mn)=1$ in \eqref{eq:exactkernel} at a small cost.
A common prime $p$ must divide $k$ because $d\mid m-n$.
Its cost per entry is at most
$\sum_{p\mid k,\,k\le Q}(Q/k)^2\ll Q^2/p^2\le Q^{2/3}$.
This gives a norm $O(NQ^{2/3})$. Both errors are
$o(Q^2/\log Q)$.

There is also a bound that works for all distinct primes.
At a fixed $d\mid m-n$ at most $Q/(md)+Q/(nd)$ indices
$k\le Q/d$ are lost. Thus the absolute error per entry
in dropping coprimality is at most
\[
              Q(1/m+1/n)\tau(|m-n|).
\]
Summing the squares costs $O(Q^2N\log^3(2N))$, by
$\sum_{h\le N}\tau(h)^2\le\sum_{h\le N}d_4(h)
\ll N\log^3(2N)$ and $\sum_m m^{-2}<\infty$.
We still remove the small primes for the projection
estimate in Lemma~\ref{lem:primes}.

\subsect{Additive phases}
Let $M$ be the smallest power of two at least $\max(N,Q)$.
Extend the coefficients on primes $>Q^{2/3}$ by zeros to
$[1,M]$. On this full interval put
\[
   \mathsf K(m,n)=\sum_{Q/2<kd\le Q}\mu(k)\varphi(d)\one_{d\mid m-n},
       \qquad \mathsf K^\circ=\mathsf K-\left(\sum_{Q/2<q\le Q}\varphi^*(q)\right)I.
\]
Write $e(x)=e^{2\pi i x}$. For a reduced fraction $a/c$ modulo one
the coefficient of $e((m-n)a/c)$ in the expansion of $\mathsf K$ is
\begin{equation}\label{eq:additive}
     \sum_{\substack{Q/2<cl\le Q\\(c,l)=1}}
                         \frac{\varphi(c)}{c}\frac{\mu(l)}{l}.
\end{equation}
Indeed, for each $q=cl$ we have to sum
$\mu(q/d)\varphi(d)/d$ over $c\mid d\mid q$. For a prime $p$
dividing $l$ the difference of the two local terms is zero
unless that prime occurs once in $q$, in which case the
difference is $-1/p$. This proves \eqref{eq:additive},
whose absolute value is at most
$\sum_{Q/(2c)<l\le Q/c}1/l\le2$ for every $c\le Q$.
The distance modulo one between any two of these fractions
is at least $Q^{-2}$. The additive large sieve \cite{MV},
in the form of \cite[Theorem~15.5]{Ked}, bounds the
sum of squares of Fourier sums of length $M$ at these
fractions by $M+Q^2$ times the squared norm of the
coefficients. Consequently
\begin{equation}\label{eq:op}
               \norm{\mathsf K^\circ}_{\rm op}\ll Q^2 .
\end{equation}
The remaining task is to exploit prime support on both sides
of the matrix to gain the logarithmic factor in \eqref{eq:als}.

\section{Projections on successive blocks}\label{sec:projections}

Let $P$ run over powers of two with
$\max(2,M/Q)\le P\le Q^{1/100}$. We will approximate the
matrix more accurately as $P$ grows. Small $P$ gives a
short list of frequencies and hence a better estimate for
the projection of a vector supported on primes. Each time
we enlarge the list we will only have to estimate the
change in the compressed matrix. Use the parameters
\begin{equation}\label{eq:aux}
     K=E=P^3,\quad D=2P^7,\quad
      H=2^{\lfloor\log_2(Q/P^8)\rfloor}.
\end{equation}
Divide $[1,M]$ into consecutive blocks of $H$ integers.
On each block project orthogonally onto the span of $e(mx)$
for $x$ in the set $\mathcal F_D$ of reduced fractions
modulo one of denominator $\le D$. These include zero.
Let $\Pi_P$ be the direct sum of these projections.
A matrix whose entries on each pair of blocks depend only
on the difference $m-n$ modulo a single $c\le D$ is unchanged
by projection on both sides, by Fourier expansion modulo $c$.

\begin{lem}\label{lem:compression}
For all the indicated $P$,
\begin{equation}\label{eq:compression}
        \norm{\mathsf K^\circ-\Pi_P \mathsf K^\circ\Pi_P}_{\rm op}\ll Q^2/P.
\end{equation}
\end{lem}

\begin{proof}
It suffices to find a matrix $B=\Pi_P B\Pi_P$ at distance
$O(Q^2/P)$ from $\mathsf K^\circ$. Indeed the norm of the difference
in \eqref{eq:compression} will be at most
$2\norm{\mathsf K^\circ-B}_{\rm op}$.

\subsect{The range $k>K$}
In this part of $\mathsf K$ keep the diagonal for the moment.
All additive denominators $c$ are at most $Q/K$. The
coefficient for a reduced fraction of denominator $c$ is
$\ll(Q/c)\log(2K)$, by subtracting from \eqref{eq:additive}
the part with $k\le K$. For this subtracted part count at
most $Q/(ck)$ multiples of $c$ and use $\varphi(d)/d\le1$.
Keep in $B$ all terms for $c\le D$. For $U<c\le2U$ above
that limit the norm is $\ll (Q/U)\log(2K)(M+U^2)$ by the
additive large sieve. Summing the two geometric series costs
\[
                        \ll Q\log(2K)(M/D+Q/K).
\]
Removing the diagonal of the part with $k>K$ costs at most
$\sum_{k>K}(Q/k)^2\ll Q^2/K$ in norm.

\subsect{The range $k\le K$}
Use only entries with $m\ne n$. Write
$j=|m-n|/d\le 2kP$ and expand
$\varphi(d)=d\sum_{\ell\mid d}\mu(\ell)/\ell$.
For $\ell>E$ the absolute sum in each row or column is at most
\[
   \ll\sum_{k\le K}\sum_{d\le Q/k}
         d\sum_{\substack{\ell\mid d\\\ell>E}}
              \frac1\ell\frac Md
     \ll MQ\log(2K)/E .
\]
Here the number of nonzero differences in the row divisible
by $d$ is at most $2M/d$. These row and column bounds also
bound the operator norm, by Cauchy's inequality.

The terms left are sums with coefficients $\mu(k)\mu(\ell)/\ell$
of the matrices
\[
  \one_{j\ell\mid m-n} f_{kj}(|m-n|),\qquad
  f_{kj}(v)=\frac{v}{j}\one_{Qj/(2k)< v\le Qj/k}.
\]
This formula includes zero on the diagonal. Replace the
distance in $f_{kj}$ by the distance between the starts of
the two blocks. Keep the congruence on the original indices.
The resulting matrix can be put in $B$ since
$j\ell\le 2KPE=D$.

For fixed $k,j,\ell$, before the coefficient, this replacement
costs $O(MH/j+HQ/k)$ in each row or column. Away from the
two jumps the distance changes by at most $2H$ and the slope
is at most $1/j$. Only $O(H)$ indices are within $2H$ of
a jump, where we use the maximum $Q/k$. Summing over
$\ell\le E$, $j\le 2kP$ and $k\le K$ costs
\[
                      \ll (M+QP)HK\log^2(2P).
\]
Since $M\le QP$, the choices \eqref{eq:aux} bound all the
errors by $O(Q^2/P)$. This proves the lemma.
\end{proof}

\begin{lem}\label{lem:primes}
For a vector $a$ supported on primes above $Q^{2/3}$,
\begin{equation}\label{eq:primes}
          \norm{\Pi_P a}_2^2\ll
            \frac{\log(2P)}{\log Q}\norm{a}_2^2.
\end{equation}
\end{lem}

\begin{proof}
We give the local sieve argument, related to
\cite[Lemma~10.1]{Ram}. In a block of length $H$ consider
$U(m)=\sum_{x\in\mathcal F_D}b_xe(mx)$. Two distinct
frequencies have distance at least $1/D^2$ modulo one.
Thus the squared norm on the block is at least
$(H-O(D^4))\sum|b_x|^2$, by the geometric sum estimate
and $(\sum|b_x|)^2\ll D^2\sum|b_x|^2$. Here
$D^4/H\ll P^{36}/Q\le Q^{-0.64}$.

Write $Z=Q^{1/10}$ and put
\[
 R_0(m)=\sum_{r\le Z}'\frac{\mu(r)c_r(m)}{\varphi(r)},\qquad
 W_0=\sum_{r\le Z}'\frac{\mu^2(r)}{\varphi(r)}
                         \gg\frac{\log Z}{\log(2D)} .
\]
Here the prime on the sum restricts all prime factors to
be $>D$ and $c_r(m)=\sum_{a\bmod r}^{*} e(am/r)$.
For the bound on $W_0$, the unrestricted sum is
$\gg\log Z$ by the positive density of squarefree integers.
Separate the factors up to $D$ to bound this unrestricted sum
above by
$W_0\prod_{p\le D}(1+1/(p-1))\ll W_0\log(2D)$.

The multiplier $R_0(m)$ equals $W_0$ at the primes in question,
since $c_r(m)=\mu(r)$ for $(r,m)=1$ by inclusion-exclusion.
The frequencies in $U R_0$ are all distinct. Indeed the
part of the reduced denominator with prime factors above $D$
recovers $r$, and the numerators are then recovered by
reduction modulo the two coprime denominators.
Their denominators are at most $DZ$. The additive large
sieve on the block gives
\[
     \sum_{m\ {\rm in\ block}}|U(m)R_0(m)|^2
               \le (H+(DZ)^2)W_0\sum_x|b_x|^2 .
\]
Since $(DZ)^2/H\ll P^{22}Q^{-4/5}\le Q^{-0.58}$,
restricting $U$ to the indicated primes
leaves at most $O(1/W_0)$ of its squared norm. Apply this
to $\Pi_P a$ in the identity
$\norm{\Pi_P a}_2^2=\langle a,\Pi_P a\rangle$ and use Cauchy
on the prime support to obtain \eqref{eq:primes}.
\end{proof}

The local argument also works with $\mu(r)/r$ in place
of $\mu(r)/\varphi(r)$. At the indicated primes the new
multiplier equals $W=\sum_{r\le Z}'\mu^2(r)/r$, and its
squared coefficient norm is at most $W$. Two elementary
bounds suffice for this version. First, the sum of a
nonconstant rational phase of denominator at most $(DZ)^2$
over a block is at most $(DZ)^2$ in modulus, by removing
complete periods. Thus the error in the Gram matrix estimate
is $O((DZ)^4)=o(H)$, since $(DZ)^4/H\ll Q^{-0.24}$.

Second, write $S=\prod_{p\le D}(1+1/p)$. Splitting an
integer into a square times a squarefree integer gives
\[
  \log Z\le\sum_{n\le Z}\frac1n\le \zeta(2)SW.
\]
To see that $S\ll\log(2D)$, sum over squarefree $u$ with
all prime factors at most $D$. Then
\[
  \sum_u\frac{\log u}{u}
     =S\sum_{p\le D}\frac{\log p}{p+1}\le 2S\log D.
\]
For the last inequality, sum $\log n=\sum_{d\mid n}\Lambda(d)$
over $n\le D$, using $\lfloor D/d\rfloor\ge D/(2d)$.
At least half the sum $S=\sum_u1/u$ therefore comes from
$u\le D^4$. This proves the claimed bound on $S$ and gives
$W\gg\log Z/\log(2D)$.

\begin{proof}[Proof of Theorem~\ref{th:als}]
Let $P_0$ be the least admissible power of two and double it
to obtain $P_1,\ldots,P_J$ up to the last admissible one.
Such powers exist for large $Q$ by the upper bound on $N$.
The ranges of $\Pi_P$ are nested, since the blocks subdivide
and the lists of fractions increase. Start with
$\Pi_{P_0}\mathsf K^\circ\Pi_{P_0}$, of norm $O(Q^2)$.
The difference of the compressions at $2P$ and $P$ has
norm $O(Q^2/P)$ by Lemma~\ref{lem:compression} and acts on
the range of $\Pi_{2P}$ on both sides. Indeed
$\Pi_P\Pi_{2P}=\Pi_{2P}\Pi_P=\Pi_P$, so in the difference
we may replace both input vectors by $\Pi_{2P}a$. By
Lemma~\ref{lem:primes}, the initial contribution and the
sum of all the differences to the quadratic form are at most
\[
 \ll\frac{Q^2\norm a_2^2}{\log Q}
       \left(\log(2P_0)+\sum_{j<J}\frac{\log(4P_j)}{P_j}\right)
 \ll Q^2\norm a_2^2\frac{\log(2+N/Q)}{\log Q}.
\]
The remaining operator has norm $O(Q^2/P_J)$ and
$P_J>Q^{1/100}/2$. Reinstating the diagonal and the errors
from \eqref{eq:exactkernel} proves \eqref{eq:als}.
\end{proof}

\section{Two prescribed heights}\label{sec:mass}

We return to \eqref{eq:parameters}. For comparison, Chandee,
Lee, Liu and Radziwi\l\l\ \cite[Theorem~2 and Proposition~1]{CLLR}
study, under GRH, a pair correlation function averaged over
primitive characters and a corresponding mean square over
primes, with a fixed smooth test. Basak and Chandee study
moments of correlation surfaces under GRH
\cite[Theorems~1.1, 1.2 and 1.5]{BC}. Their prime power
estimates use fixed smooth functions of compact support
\cite[Theorem~1.3 and Corollary~1.4]{BC}. Our weight on the primes
varies with $L$. Its centre in the logarithmic variable is
within $o(\sqrt L)$ of $\log Q$. This will let us use
Theorem~\ref{th:als} without a hypothesis on zeros.

\subsect{The prime coefficients}
Write $z_n=\log(n/R)/\sqrt L$ and
\[
  G(z)=\frac{e^{-z^2/(2\nu)}}{\sqrt{2\pi\nu}},\qquad
  G_L(z)=\sqrt L\,e^{v/2}W(e^v),\qquad v=-bL+\sqrt L\,z.
\]
By Lemma~\ref{lem:profiles}, $G_L$ is bounded in Schwartz
space and $\sup_z|G_L(z)-G(z)|\ll_b L^{-1}$.
By Lemma~\ref{lem:explicit}, for $Q/2<q\le Q$,
\begin{equation}\label{eq:coeff}
 \begin{split}
 -\widetilde Z_\chi(t)
     &=\sum_n a_t(n)\chi(n)+O(X^{b-1/2}L^{O(1)}),\\
 a_t(n)&=\frac{\Lambda(n)}{\sqrt{Ln}}
                  G_L(z_n)e^{-it\sqrt L z_n}.
 \end{split}
\end{equation}
In fact $e^{-ibLt}(n/X)^{-it}=e^{-it\sqrt L z_n}$.
Throughout this section, an $L^p$ norm on characters uses
the finite measure $\mathbb M$ of Theorem~\ref{th:mass}.

For each integer $j$ and fixed $k>0$,
\begin{equation}\label{eq:bands}
   \sum_{j\le z_n<j+1}|a_t(n)|^2
                      \ll_{k,b}\sqrt L (1+|j|)^{-k}.
\end{equation}
Divide the band into $O(\sqrt L)$ intervals of length at
most one in $\log n$. On each, Chebyshev's bound gives
$\sum\Lambda(n)^2/n\ll 1+L+(1+|j|)\sqrt L$, and the extra
power of $1+|j|$ is absorbed by the decay of $G_L$.

For $n\le Q^2$, the multiplicative large sieve gives the
same bound \eqref{eq:bands} for the squared $L^2$ norm of
the corresponding character sum on each band. For $n>Q^2$
use the intervals $u<\log(n/X)\le u+1$, $u\in\Z$, in the
proof of Lemma~\ref{lem:sieve}. Here $Q^2+Xe^u\ll Xe^u$ on
a nonempty interval, so after division by $Q^2$ the squared
norm is at most
\[
                 \ll (1+L+|u|)^2(X/Q^2) M_{1,u}^2 .
\]
Summing the norms costs $\ll(\sqrt X/Q)L^{O(1)}$.
Hence we can restrict \eqref{eq:coeff} to $|z_n|\le L^{1/4}$
with $L^2$ error $O_D(L^{-D})$ for each fixed $D$.
On this range the powers of primes of exponent at least
two contribute an exponentially small norm. Indeed all the
indices are $R^{1+o(1)}$, there are at most $R^{1/2+o(1)}$
such powers and each coefficient is $O(\sqrt{L/n})$.
Apply the large sieve once more.

\subsect{The mixed second moment}
Take the product of the sums for $t$ and $s$, conjugating
the latter. The trimming errors just proved are negligible
by Cauchy and \eqref{eq:bands}. Apply the sesquilinear form
of \eqref{eq:als} to each pair of bands $j,j'$. This form
follows since a bound for a Hermitian quadratic form gives
the operator norm of its matrix. Take $N$ to be the larger
upper endpoint, rounded up after trimming. Then
\[
  \frac{\log(2+N/Q)}{\log Q}
               \ll_b\frac{1+|j|+|j'|}{\sqrt L}
\]
and $N\le Q^{1.001}$ for large $L$. By \eqref{eq:bands},
the error after division by $Q^2$ is
$\ll_{k,b}(1+|j|+|j'|)(1+|j|)^{-k}(1+|j'|)^{-k}$
for every fixed $k$. The sum is $O_b(1)$.

One can also sum a single sequence of errors. Write
$\mathcal E$ for the difference between the two forms in
\eqref{eq:als}, divided by $Q^2$, in sesquilinear form.
Let $u_j,v_j$ be the two trimmed prime vectors further
restricted to $z_p\le j$, starting at $j=0$. The initial
error is $O_b(1)$ by \eqref{eq:als} with $N=R$ and the
bound $\|u_0\|_2,\|v_0\|_2\ll_b L^{1/4}$. At the next step
\[
 \mathcal E(u_{j+1},v_{j+1})-\mathcal E(u_j,v_j)
  =\mathcal E(u_{j+1}-u_j,v_{j+1})
    +\mathcal E(u_j,v_{j+1}-v_j).
\]
In each term the difference vector has norm
$\ll_b L^{1/4}(1+j)^{-4}$ by \eqref{eq:bands}. The
other norm is $\ll_b L^{1/4}$, and the factor in
\eqref{eq:als} after normalisation is $\ll_b (1+j)/\sqrt L$.
Thus the increments sum absolutely to $O_b(1)$, uniformly
up to $j=\lceil L^{1/4}\rceil$.

The error terms in \eqref{eq:diagonal} cost $o(1)$ by
\eqref{eq:bands}, since every retained prime is at least
$R e^{-L^{3/4}}$. It remains to compute
\begin{equation}\label{eq:pcov}
 \frac{3}{8\zeta(2)^2}
  \sum_{|z_p|\le L^{1/4}}\frac{\log^2 p}{Lp}
        |G_L(z_p)|^2e^{-i(t-s)\sqrt L z_p}.
\end{equation}

The classical prime number theorem with remainder
$O(xe^{-c\sqrt{\log x}})$ suffices. In fact the case $q=1$
of Bombieri--Vinogradov, after removing prime powers of
exponent at least two at cost $O(\sqrt x\log^2 x)$, gives
$\sum_{p\le x}\log p=x+O_D(x/(\log x)^D)$ for each fixed $D$.
In \eqref{eq:pcov} let $f(x)$ be the weight left after
removing one logarithm. Since $\log x\asymp_b L$, we have
$|f(x)|+x|f'(x)|\ll_b L^B/x$ for $B>0$. Partial summation
costs $O_{b,D}(L^{B+1-D})$, using $\int\dd x/x\ll L$ over the
interval. We take $D>B+2$. Substituting
$x=R e^{\sqrt L z}$ gives
\[
  \frac{3\sqrt L}{8\zeta(2)^2}\int_\R
       (1-b+z/\sqrt L)|G_L(z)|^2e^{-i(t-s)\sqrt L z}\dd z+o(1),
\]
where the extension of the integral uses the Schwartz bounds.
The term with $z/\sqrt L$ contributes $O_b(1)$.
Replacing $|G_L|^2$ by $|G|^2$ costs $O_b(1/\sqrt L)$ by the
uniform error and the bounded $L^1$ norms on $\R$.
The Fourier integral of $|G|^2$ at frequency $u$ in the
convention $e^{-iuz}$ is
$(2\sqrt{\pi\nu})^{-1}e^{-\nu u^2/4}$. This proves \eqref{eq:cov}.

\subsect{Counting characters with large values}
For prime sums with a fixed test function a first moment
lower bound over primitive characters of either parity is
given in \cite[Corollary~12.2]{Pou}. Here we can use part
of the varying weight itself as a test against the whole sum.
Consider the part
\[
                   A_\chi(t)=\sum_{-2<z_p<-1}a_t(p)\chi(p) .
\]
The mixed calculation, now with the second coefficient
restricted to this interval and $s=t$, gives
\begin{equation}\label{eq:short}
 -\mathbb M\big(\widetilde Z_\chi(t)\overline{A_\chi(t)}\big)
   =\frac{3(1-b)}{8\zeta(2)^2}\sqrt L
                     \int_{-2}^{-1}|G(z)|^2\dd z+O_{b,B}(1).
\end{equation}
The same prime number theorem handles the two extra
endpoints. Including either endpoint changes the prime
sum on the diagonal by $O_b(L e^{2\sqrt L}/R)$.
The integral is positive. We chose the interval so
that all its primes are at most $R e^{-\sqrt L}<Q$.
Consequently $A_\chi(t)^2$ is a sum of length at most $Q^2$.
Each product has at most two ordered representations as a
product of primes. By the multiplicative large sieve,
\[
       \mathbb M|A_\chi(t)|^4
               \ll \left(\sum_{-2<z_p<-1}|a_t(p)|^2\right)^2
               \ll_b L .
\]
H\"older in \eqref{eq:short} gives $\norm{Z(t)}_{4/3}\gg_b L^{1/4}$.
Since $\norm{Z(t)}_2\ll_b L^{1/4}$ by \eqref{eq:cov},
interpolation gives $\mathbb M |Z_\chi(t)|\gg_b L^{1/4}$.
The total mass of $\mathbb M$ is bounded. Discard values
below a small multiple of $L^{1/4}$ and apply Cauchy's
inequality to the rest. This gives the asserted count.

Alternatively, let $E$ be the set where
$|Z_\chi(t)|\ge aL^{1/4}$ and put $m(E)=\mathbb M\one_E$.
The contribution from its complement to \eqref{eq:short}
is $\ll_b a\sqrt L$, by the fourth moment of $A$ and the
bounded total mass. On $E$, Cauchy's inequality twice gives
\[
 \abs{\mathbb M\big(\one_E\widetilde Z_\chi(t)
                       \overline{A_\chi(t)}\big)}
 \le \|Z(t)\|_2\,\|A(t)\|_4\,m(E)^{1/4}
 \ll_b \sqrt L\,m(E)^{1/4}.
\]
Choosing $a>0$ small enough in terms of the main term in
\eqref{eq:short} gives $m(E)\gg_b1$ directly. Both constants
can be fixed before $B$.

\subsect{Products after the exclusions}
Of the moduli in $(Q/2,Q]$, only $o(Q)$ fail to lie in
$\QQ$ by Section~\ref{sec:exclusion}. Since each carries at
most $Q$ characters, at least $c_bQ^2/2$ large values
remain on $\QQ$ in this interval. Moduli with fewer than
$c_bQ/4$ such values account for at most $c_bQ^2/4$ of
them. Hence at least $c_bQ/4$ moduli have at least
$c_bQ/4$ large values each. At each such $q$, the count of
tuples violating \eqref{eq:relation} is at most
\[
   q^{2r-1}\frac Xq
       \exp\big(-L^\theta+O_r(L^\alpha(\log L)^4)\big)
                                      =o(q^{2r}).
\]
Here we used the fibre bound and the number of subgroups
preceding \eqref{eq:expense}. Thus $\gg_{b,r} Q^{2r}$
tuples of large values survive for each of the indicated
moduli. Their absolute products are $\gg_{b,r} L^{r/2}$.
Since $1/\varphi(q)\ge1/Q$, summation over these moduli
proves \eqref{eq:abs}. For $r=1$ the weighted sum at
a single modulus is at most $V_q(t)^2$ by Cauchy applied
to the sum of $|Z_\chi(t)|$. Summing and using
\eqref{eq:cov} gives the matching upper bound and completes
the proof of Theorem~\ref{th:mass}.

\section{How small can the window be?}\label{sec:width}

The proof of Lemma~\ref{lem:explicit} uses a uniform tail
estimate for a single character. We now ask how small a
half-width can work for transforms subject to similar bounds.
The size allowed on $\Re s=0$ reflects the cost of summing
the corrections over $X^{1-b-o(1)}$ moduli. The size required at
$1/2$ retains the second normalisation used in the proof.

\Needspace{8\baselineskip}
\begin{prop}\label{prop:width}
For each $X$ let $G_X$ be bounded and holomorphic on the
strip $0<\Re s<1$, continuous up to the boundary. The bound
may depend on $X$. Let $T_X\ge0$. Fix $0<b<1/4$ and suppose as $X\to\infty$
that
\begin{align}
  |G_X(1/2)|&\ge X^{-o(1)},&
  \sup_u |G_X(iu)|&\le X^{b+o(1)},&
  \sup_u |G_X(1+iu)|&\le X^{o(1)},\label{eq:budgets}\\
  \sup_{|u|\ge T_X}|G_X(1+iu)|&\le X^{-1+o(1)}.
                    &&&&\label{eq:right}
\end{align}
Then
\begin{equation}\label{eq:lower}
         \liminf_X T_X\ge\frac1\pi\log\cot\left(\frac{\pi b}{4}\right).
\end{equation}
If \eqref{eq:right} also holds on the left boundary, with
$G_X(iu)$ in place of $G_X(1+iu)$, then
\[
  \liminf_X T_X\ge
             \frac1\pi\log\cot\left(\frac{\pi b}{4(b+2)}\right).
\]
\end{prop}

\begin{proof}
Viewed from $1/2$, harmonic measure on each boundary has
density $1/(2\cosh(\pi u))$. Indeed $s\mapsto e^{i\pi s}$
maps the strip to the upper half-plane and $1/2$ to $i$.
The density follows by changing variables in
$\dd x/(\pi(1+x^2))$. On each side the part with $|u|\ge T$
has mass
\[
       a(T)=\int_{|u|\ge T}\frac{\dd u}{2\cosh(\pi u)}
                       =\frac2\pi\arctan(e^{-\pi T}).
\]
Apply the sub-mean inequality to
$\max\{\log|G_X|,-2\log X\}$ at $1/2$. After mapping to
the disc we may pass to the boundary by bounded convergence
for each $X>1$, since the two points at infinity have measure
zero. The truncation handles zeros of $G_X$ and is below
each of the boundary ceilings. On the right, a mass $a(T_X)$
pays a full power of $X$. On the left the total mass is
$1/2$. Dividing by $\log X$ gives
\[
             0\le b/2-a(T_X)+o(1).
\]
With both tail conditions the bound is instead
$0\le b/2-(b+2)a(T_X)+o(1)$. Inverting $a$ proves both
assertions.
\end{proof}

\begin{prop}\label{prop:exact}
Let $a\ge0$. Require the same regularity, the central lower
bound in \eqref{eq:budgets} and the boundary ceilings
\[
\begin{array}{c|cc}
     & |u|<T_X & |u|\ge T_X\\ \hline
 |G_X(iu)|     & X^b & X^{b-a}\\
 |G_X(1+iu)|   & 1   & X^{-1}
\end{array}
\]
for all sufficiently large $X$. Such a family exists if and only if
\[
       \liminf_X T_X\ge
          \pi^{-1}\log\cot\left(\frac{\pi b}{4(1+a)}\right).
\]
\end{prop}

\begin{proof}
Write $m(T)=2\arctan(e^{-\pi T})/\pi$. The mean of the
boundary exponents in the table is $b/2-(1+a)m(T_X)$.
The preceding argument, truncating below $-(2+a)\log X$,
requires this mean to be at least $-o(1)$, which is exactly
the stated condition.

Conversely, map the strip conformally to the unit disc,
sending $1/2$ to zero. On the circle the exponents give a
step function with a bounded number of jumps. Choose a smooth
real minorant $g$ of this function with loss in normalised
mean at most $1/\log X$. For instance, set the value to the
smallest exponent near every endpoint, including the two
images of infinity, and interpolate smoothly within each arc.
The neighbourhoods can be arbitrarily short at each $X$.
The series
\[
       H(z)=\widehat g(0)+2\sum_{n\ge1}\widehat g(n)z^n,
 \qquad
       \widehat g(n)=\int_0^{2\pi}g(e^{iv})e^{-inv}
                                      \frac{\dd v}{2\pi}
\]
converges absolutely on the closed disc, with $\Re H=g$ on
the circle. Pull back $\exp(H\log X)$ to the strip.
The boundary ceilings hold pointwise and the exponent at
$1/2$ is the mean of $g$, at least $-o(1)$. This proves
sufficiency.
\end{proof}

The choices $a=0$ and $a=b+1$ give the thresholds in
Proposition~\ref{prop:width}. This construction supplies
only the strip bounds. For example, it gives no control of
the two profiles of Lemma~\ref{lem:profiles}.

The transform \eqref{eq:F} has both tail bounds by
\eqref{eq:tails}. At the left boundary the cost is at most
$X^b$, within \eqref{eq:budgets}. For comparison, subtract $\pi^{-1}\log(1/b)$ from
our half-width and from the two lower bounds, in the order
in which they appear. The three limits as $b\downarrow0$ are
\[
   \frac{\log 16}{\pi},\qquad
   \frac{\log(4/\pi)}{\pi},\qquad
   \frac{\log(8/\pi)}{\pi},
\]
by \eqref{eq:parameters} and $x\cot x\to1$ as $x\to0$.
Thus the leading coefficient agrees for this class of
transforms. The calculation concerns these boundary conditions.
A bound for $X^\rho F(\rho-it)$ at discarded zeros could
allow larger values of $F$ at the boundary. Cancellation
among those zeros could also permit a shorter window.

\subsect{What remains}
The interval $(Q/2,Q]$ contains $\sim Q/(2\log Q)$ primes.
The reciprocal sum estimate in Section~\ref{sec:exclusion}
excludes only $O_A(QL^{-A})$ integers there, and the lower
cutoff in \eqref{eq:Q} is $o(Q)$. Thus almost all of these
primes belong to $\QQ$. At a prime conductor $q\in\QQ$, a product in
\eqref{eq:relation} has conductor either one or the full
prime. In this example the criterion removes relations in
the finite character group. There are still $\asymp q^2$
remaining ordered pairs. There are $(q-2)^2$ to start
with, the fibre count in Section~\ref{sec:mass} excludes
only $O(X)$, and $q^2>X^{1+d/2}$. Over general conductors,
Theorem~\ref{th:mass} shows that the surviving sums have
large absolute mass at every height. What is missing is a
bound of the strength \eqref{eq:many} for the signed sum,
with the choice of class allowed to vary with the conductor.
By Theorem~\ref{th:many} this would give \eqref{eq:EH}.

\section{A shorter interval by zero density}\label{sec:short}

How far can we shorten the interval while using the same
transform? The calculation on the critical line leading to
\eqref{eq:shortT} suggests a specific radius. A zero to the
right of the line can carry more weight. Such zeros are
scarcer in two different counts, one at each modulus and
one over all conductors. The first count will control the
choice of class. The second will preserve the covariance.

Put $u=1-b$ and, for $L$ sufficiently large, write
\begin{equation}\label{eq:radius}
   \lambda_L=L^{-2/3}-\frac{(\log L)^2}{L},\qquad
   T_L=\frac1\pi\arcosh\frac{e^{u/2-\lambda_L}-1}{h}.
\end{equation}
Then $0<T_L<T_*<T$. Indeed $u>b$, $\lambda_L\to0$ from
above and $e^{u/2}-1<1$. Moreover
\[
        2T_*=\frac2\pi\log\frac{4(\sqrt e-1)}{b}+o(1)
                                  \qquad(b\downarrow0).
\]

\begin{thm}\label{th:short}
Theorems~\ref{th:pair}, \ref{th:many} and \ref{th:mass}
hold with any common half-width in $[T_L,T]$. This includes
$T_*$ and preserves the implication at each fixed $b$ in
\eqref{eq:level}.

More generally, put
\[
 H_0=e^{-(\log L)^2},\qquad
 a(\beta)=\begin{cases}
           1 & 0\le\beta\le1/2,\\
           3(1-\beta)/(2-\beta)&1/2\le\beta\le1.
          \end{cases}
\]
In the original window one can change the summand at each
occurrence of $\rho$ by any complex quantity of modulus at most
\begin{equation}\label{eq:perzero}
                       \sqrt X\, q^{-a(\beta)} H_0
\end{equation}
where $q$ is the primitive conductor. Choose the changes at
each $L,\chi,t$ before forming products or choosing classes.
In particular, one can delete any terms whose absolute values
are within this bound.
\end{thm}

We first prove the density estimate, then give the comparison
for sums and products. Only the last step will use the
particular shape of $F$.

\subsect{Two forms of the classical density estimate}
Use the following two families $\mathcal F$ of primitive
characters, omitting conductor one. Take either one conductor
$q\le X$, with $D=q$, or all conductors up to $M$, with
$2\le M\le X$ and $D=M^2$.

\begin{lem}\label{lem:density}
Uniformly for $1/2\le\sigma\le1$ and fixed $B>0$,
\begin{equation}\label{eq:density}
 \sum_{\chi\in\mathcal F}
      \#\{\rho=\beta+i\gamma:\beta\ge\sigma,\ |\gamma|\le L^B\}
              \ll_B D^{a(\sigma)} L^{O_B(1)} ,
\end{equation}
counting nontrivial zeros with multiplicity.
\end{lem}

We include the proof to specify the logarithmic loss.
An extra factor $D^\eps$ with $\eps$ fixed would lose the
endpoint in our application. We use Montgomery's detection
argument \cite[Chapter~12]{Mon}. See also Corrigan and Zhao
\cite[(2.2), (2.3) and Theorem~2.2]{CZ} for the method with
families of characters.

\begin{proof}
Both families satisfy
\begin{equation}\label{eq:family}
       \sum_{\chi\in\mathcal F}\abs{\sum_n c_n\chi(n)}^2
                         \ll(D+K)\sum_n|c_n|^2
\end{equation}
on any interval of $K$ consecutive integers. For a single
conductor extend to all characters and apply orthogonality
and Cauchy, with at most $1+K/q$ integers in each class.
For the other family use the multiplicative large sieve as
in Lemma~\ref{lem:sieve}. With an extra factor
$O(\log^2(2K))$ we may take the maximum over initial sums
inside each square. Pad the interval to a power of two,
split each initial segment into at most one dyadic block of
each size, apply Cauchy, and sum \eqref{eq:family} over
disjoint blocks at each size.

\Needspace{10\baselineskip}
\emph{The fourth moment.}
For $s=1/2+it$, $t$ real, we use
\begin{equation}\label{eq:fourth}
       \sum_{\chi\in\mathcal F}|L(s,\chi)|^4
                    \ll D L^{O(1)}(2+|t|)^{O(1)} .
\end{equation}
To verify it, move the contour in
\[
 \sum_{n\ge1}\tau(n)\chi(n)n^{-s}e^{-n/D}
     =\frac1{2\pi i}\int_{(2)}\Gamma(z)D^z L(s+z,\chi)^2\dd z
\]
to $\Re z=-3/4$. The only residue is $L(s,\chi)^2$ since
$\chi$ is nonprincipal. By \eqref{eq:family} the Euclidean
norm over $\chi$ on the left is $\ll\sqrt D L^{O(1)}$.
Indeed, sum the norms over dyadic blocks using
$\sum_{n\le y}\tau(n)^2\ll y\log^3(2y)$, which follows
from $\tau^2\le d_4$, and the exponential decay beyond $D$.

In the remaining integral use the primitive functional
equation \cite[Chapter~5]{IK}. On $\Re z=-w$,
$1/L\le w\le 3/4$, it replaces $L(s+z,\chi)^2$ by
$L(1-s-z,\bar\chi)^2$ times a factor of modulus
\[
               \ll q_\chi^{2w}(2+|t+\Im z|)^{O(1)}
\]
by Stirling's formula, with $q_\chi$ the conductor. The
gamma factors in the numerator have arguments of positive
real part throughout this region. At $w=3/4$ expand the
dual square in its absolutely convergent series.

For $n\le D$ move this finite part back to $w=1/L$.
There are no poles to cross. The factor
$D^{-w}q_\chi^{2w}$ is now bounded since $q_\chi\le D\le X^2$.
The norm of the polynomial with coefficients
$\tau(n)n^{-1/2-w+i(t+\Im z)}$ is $\ll\sqrt D L^{O(1)}$
by \eqref{eq:family}, also valid for the conjugate characters.
Integration against $|\Gamma(-1/L+iv)|$ with any fixed
polynomial weight in $v$ costs $O(L)$. For $n>D$ keep
$w=3/4$. A block $K<n\le 2K$ with $K\ge D$ now gives
a polynomial of norm $\ll\sqrt K\, K^{-3/4}\log^2(2K)$.
Sum over these blocks and multiply by at most $D^{3/4}$
apart from the height factor. The resulting bound is
$\ll\sqrt D L^{O(1)}(2+|t|)^{O(1)}$ after integration.
Polynomial growth in fixed strips and the decay of $\Gamma$
justify the contour shifts. Squaring proves \eqref{eq:fourth}.

\emph{Detection.}
Each character contributes only $L^{O_B(1)}$ zeros by the
local count used in Section~\ref{sec:zeros}. Choose just
one zero in the specified region for each character that
has one. If $\sigma\le1/2+1/L$ the bound follows by counting
characters, since $D^{1-a(\sigma)}\ll1$. Otherwise put
\[
  W_0=D^{3/(4-2\sigma)},\qquad
  M_\chi(s)=\sum_{d\le D}\mu(d)\chi(d)d^{-s},\qquad
  b_n=\sum_{\substack{d\mid n\\d\le D}}\mu(d).
\]
Here $D\le W_0\le D^{3/2}$. The sum
$\sum_n b_n\chi(n)n^{-\rho}e^{-n/W_0}$ has Mellin integrand
$\Gamma(z)W_0^z L(\rho+z,\chi)M_\chi(\rho+z)$.
Move the contour from $\Re z=2$ to $\Re z=1/2-\beta$.
The zero cancels the pole of $\Gamma$ at zero. Since $b_1=1$
and $b_n=0$ for $2\le n\le D$, at least one of the quantities
\begin{align*}
 &\abs{\sum_{n>D} b_n\chi(n)n^{-\rho}e^{-n/W_0}},\\
 &L W_0^{1/2-\sigma}\int_\R
  \abs{L(1/2+iv,\chi) M_\chi(1/2+iv)}
                      e^{-c(|v|-L^B)_+}\dd v
\end{align*}
is $\gg1$. Here $x_+=\max(x,0)$ and $c>0$ is an absolute
constant. The second expression bounds the modulus of the shifted integral
up to a constant since $\beta-1/2>1/L$.

On $K<n\le2K$, $K\ge D$, partial summation bounds the first
sum on the block by the maximum of the initial sums of
$b_n\chi(n)$ times $O((1+L^B)K^{-\sigma}e^{-K/W_0})$.
For the exponential part of the weight use monotonicity.
The maximal version of \eqref{eq:family} with $|b_n|\le\tau(n)$
gives a norm on this block of at most
\[
   \ll (1+L^B) K^{1-\sigma}\log^3(2K)e^{-K/W_0}.
\]
There are $O(L)$ blocks before $W_0$ and the remaining norms
decay exponentially in $K/W_0$, even for $\sigma=1$.
Sum the norms and square. At most
$W_0^{2-2\sigma} L^{O_B(1)}$ characters can qualify by this test.

If $J$ characters qualify by the integral, apply H\"older with
exponents $4,2,4$ over these characters at each $v$, using
\eqref{eq:fourth} and \eqref{eq:family} for $M_\chi$.
After integration,
\[
 J\ll L^{O_B(1)} W_0^{1/2-\sigma}D^{3/4}J^{1/4}.
\]
The two bounds agree since
$D W_0^{(2-4\sigma)/3}=W_0^{2-2\sigma}=D^{a(\sigma)}$.
Restoring the multiplicities proves the lemma.
\end{proof}

\subsect{Stability under changes at individual zeros}
Write $E_\chi(t)$ for the total change made under
\eqref{eq:perzero}. For each $|t|\le L^B$ we claim
\begin{equation}\label{eq:changes}
  \max_{q\le Q}\sum_{\chi\bmod q}^* |E_\chi(t)|
       \ll \sqrt X\,H_0 L^{O(1)},\qquad
  \sum_{q\le Q}\sum_{\chi\bmod q}^* |E_\chi(t)|^2
       \ll X H_0^2 L^{O(1)} .
\end{equation}
Use one bin for $\beta\le1/2$ and intervals of length $1/L$
starting at $1/2$ to its right. Within a bin the factor
$q^{a(\beta)}$ varies by a bounded ratio. In the first sum
the count at a fixed conductor is $\ll q^{a(\sigma)}L^{O(1)}$
for left endpoint $\sigma\ge1/2$ by Lemma~\ref{lem:density},
with $B$ increased by one. For the second, apply Cauchy
to the $O_{b,B}(L)$ occurrences per character. On
$M/2<q\le M$ the count is $\ll M^{2a(\sigma)} L^{O(1)}$.
In the bin to the left use only the local count, and use
this also for conductor one. These counts cancel the powers
in \eqref{eq:perzero} and its square, respectively. Summing
over bins and dyadic groups of conductors proves
\eqref{eq:changes}.

\begin{proof}[Proof of Theorem~\ref{th:short} for changes satisfying
\eqref{eq:perzero}]
The first bound in \eqref{eq:changes} controls the maximum
over classes of the change in $P_q(a,t)$ at each $q$.
Together with \eqref{eq:trivialP} and \eqref{eq:divisor}
it gives, for any fixed $r\ge1$ and $A>0$,
\begin{equation}\label{eq:changedmoment}
 \sum_{q\le Q}\frac1{\varphi(q)}
    \max_a\abs{|P_q'(a,t)|^{2r}-|P_q(a,t)|^{2r}}
                  \ll X^r L^{-A},
\end{equation}
where the prime denotes the changed sum. Indeed the
difference at $q$ is $\ll X^r \tau(q)^{2r-1}H_0 L^{O(1)}$.
The second bound in \eqref{eq:changes} costs at most
$(X/U)H_0^2 L^{O(1)}$ in the squared norm on a dyadic
interval as in \eqref{eq:sieve}, since
$1/\varphi(q)\ll L^{O(1)}/U$ there. Thus the bound of
Lemma~\ref{lem:sieve} persists. The weighted diagonal of
Section~\ref{sec:moments} stays $O_A(X L^{-A})$ by the
triangle inequality for the norm, including at the small
moduli. This proves the transfer for Theorem~\ref{th:pair}.

For Theorem~\ref{th:many} use \eqref{eq:point} for both
sets of coefficients. Its proof uses only the Fourier
maximum bound in \eqref{eq:trivialP} and the second norm,
and its sum uses \eqref{eq:sieve}. All three estimates hold
with the changes. Thus \eqref{eq:changedmoment} also bounds
the summed maximum of the absolute difference of the
restricted signed sums by $O_A(X^r L^{-A})$. This comparison
takes place after the original explicit formula. It requires
no analogue of Lemma~\ref{lem:explicit} with the same error
for each changed character.

Finally $(\mathbb M|E_\chi(t)|^2)^{1/2}$ is at most
$(\sqrt X/Q)H_0 L^{O(1)}$ up to a constant. This saves a
power of $X$. By Cauchy and \eqref{eq:cov} at equal heights,
the covariance changes by $o(1)$. Only $o(Q^2)$ characters
can change by more than any fixed positive multiple of
$L^{1/4}$. Halve the original large value threshold and use
the same tuple count and upper bound as in
Section~\ref{sec:mass}. This proves the transfer for
Theorem~\ref{th:mass}.
\end{proof}

\Needspace{7\baselineskip}
\subsect{Comparison across the strip}
\begin{proof}[Completion of the proof of Theorem~\ref{th:short}]
Put $y=\gamma-t$, $x=|\beta-1/2|$ and
$D_0=\log|1+h\sin(\pi(\beta+iy))|$. The summand has modulus
\[
           |X^{\rho-1/2}F(\rho-it)|=X^{b-1/2+u\beta-D_0}.
\]
It suffices for \eqref{eq:perzero} with $q\le Q$ that
\begin{equation}\label{eq:target}
    D_0\ge u(\beta+a(\beta)-1)-a(\beta)L^{-2/3}
                                       +(\log L)^2/L .
\end{equation}
Writing $C=h\cosh(\pi y)$, we have
\[
    e^{2D_0}=1+2C\cos(\pi x)+C^2-h^2\sin^2(\pi x).
\]
This increases with $|y|$. At $|y|=T_L$,
$C=e^{u/2-\lambda_L}-1$, so
$C+2h\le e^{1/2}-1+2(e^{1/8}-1)<1$.
Hence $4(C+h^2)\le(1+C)^2$, and at this height
\[
 e^{2D_0}\ge (1+C)^2-2(C+h^2)(1-\cos(\pi x))
                \ge (1+C)^2\cos^2(\pi x/2).
\]
On $[0,1/2]$ the function $-\log\cos(\pi x/2)$ is convex
in $x^2$ since $\tan v/v$ increases for $0<v\le\pi/4$.
Its chord therefore bounds it by $2(\log 2)x^2$. We obtain
\begin{equation}\label{eq:chord}
       D_0\ge u/2-\lambda_L-2(\log 2)x^2
                                    \qquad(|y|\ge T_L).
\end{equation}

The difference
\[
 G_0=\tfrac12-(\beta+a(\beta)-1)=
 \begin{cases}
  x&(\beta\le1/2),\\
  x(1+2x)/(3-2x)&(\beta\ge1/2)
 \end{cases}
\]
satisfies $G_0\ge x/3$ and $G_0\ge2x^2$. For the latter
bound on the right use $(1-2x)^2\ge0$. Also $1-a(\beta)$ is zero
on the left and $x+G_0\le4G_0$ on the right. Consequently
\[
 u G_0-2(\log2)x^2
       \ge (u-3/4)G_0
       \ge (1-a(\beta)) L^{-2/3}
\]
as soon as $4L^{-2/3}\le1/4-b$, using $\log2<3/4$.
Substitution in \eqref{eq:chord} gives \eqref{eq:target},
including $x=0$. This permits all deletions outside the
shorter interval.
\end{proof}

At $\beta=1/2$ and $|y|=T_L$ there is equality in
\eqref{eq:target}. The bound \eqref{eq:perzero} would thus
be exact with the continuous parameter $q=Q$. This concerns
the comparison of weights. It asserts neither the presence
of a zero there nor a lower bound for a signed sum.

The term $L^{-2/3}$ in \eqref{eq:radius} uses the margin
$\log(R/Q)=L^{1/3}$. Its effect on the radius tends to zero.
The fixed improvement from $T$ to $T_*$ comes from measuring
the cost at the zeros with their full weights. It leaves
open the signed estimate in \eqref{eq:pair}.

\Needspace{8\baselineskip}
\subsect{Formalisation}
The \href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/tree/4efb3b705af54850a096b06076dcd656c5898155}{Lean development at \texttt{4efb3b705af5}}
uses Lean and Mathlib 4.37.1. Its
\href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/4efb3b705af54850a096b06076dcd656c5898155/WindowChallenge.lean}{29 statements} cover the
fourteen numbered results of the first edition, as well as
Proposition~\ref{prop:exact}, identities, examples and bounds. They are archived in
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-23-000088&version=1}{\texttt{PALOMAR-2026-12-23-000088}, version~1}.
The \href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/4efb3b705af54850a096b06076dcd656c5898155/docs/proof-map.md}{statement map}
gives the correspondence and the
\href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/4efb3b705af54850a096b06076dcd656c5898155/docs/changes.md}{proof notes} record differences
between the arguments. The earlier file \texttt{SignedUnion.lean}
in the \href{https://doi.org/10.5281/zenodo.25484619}{first edition}
treated subgroups in Lean 4.35.0. The new formal proof covers
the translates already present in the written statement
of Lemma~\ref{lem:coset}.

The 29 proofs do not use GRH. For
Proposition~\ref{prop:forward} we adapted the Lean proof of the
classical Bombieri--Vinogradov theorem in \cite{Hubbard},
including the maximum over the endpoint. The adaptation and
its sources are \href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/4efb3b705af54850a096b06076dcd656c5898155/THIRD_PARTY/goldbach-lean/CHANGES.md}{documented in the repository}.
The formal proof of Lemma~\ref{lem:explicit} uses the line
$\Re s=-1/25$. Lemma~\ref{lem:sieve} follows from the
multiplicative large sieve. For Theorem~\ref{th:mass} the
formal proof replaces the profile by its Gaussian before
applying Theorem~\ref{th:als}.

For Proposition~\ref{prop:reverse} the Lean proof uses the
finite interpolation at one scale. In Lemma~\ref{lem:primes}
it uses the multiplier with coefficients $\mu(r)/r$.
The \href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/4efb3b705af54850a096b06076dcd656c5898155/WindowSolution.lean}{proofs} use only the axioms
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. In particular the external analytic
estimates used in Lean come with proofs.

The \href{https://github.com/Vulkin-prog/prime-variance-lean/tree/ee507c1dca1c2d8ad825ade691d9069d1abea1ce}{Lean project}
for \cite{Pou} supplies character and sieve estimates and the analytic
libraries. These include the local zero counts of
\cite{Zeta23} and code adapted from R.~Banthia's work on
prime sums in progressions through V.~Vojdanovski's
\href{https://github.com/Vlado-V/ordinary-chowla/tree/eb022d3b81880c295389e55757edebb56e03eb8d}{ordinary Chowla project}.
We prove the explicit formula for the weight in
\eqref{eq:F} here.
A separate \href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/blob/5a9e80785beea8a934a684140a6ca1c879fdea9a/ProofNotes/PrimeBand.lean}{Lean proof}
checks the count of admissible prime conductors in the last
example of Section~\ref{sec:width}.

\Needspace{7\baselineskip}
The radius $T_*$ comes from the
\href{https://github.com/Vulkin-prog/elliott-halberstam-windows-lean/tree/5a9e80785beea8a934a684140a6ca1c879fdea9a/ProofNotes}{supplementary notes at \texttt{5a9e80785bee}}.
Their proof for $T_*$ uses the location of zeros via
\texttt{New.grh} \cite{Alpoge}. They also give a strip argument for an
intermediate radius. The density argument in
Section~\ref{sec:short} uses neither this location nor the
supplementary proofs. Theorem~\ref{th:short} and
Lemma~\ref{lem:density} are outside the 29 registered statements.

The separate file \texttt{ShortWindow.lean} supplied with
this edition uses Lean 4.35.0. It proves the exponent
identities of the two detection estimates, the sufficiency
of the radius in \eqref{eq:radius} for the pointwise comparison
and the resulting bound on the complex kernel. It uses
$\cos(\pi x/2)\ge e^{-3x^2/2}$ for $|x|\le1/2$, obtained by
convexity of the exponential in $x^2$ and the quadratic
lower bound on the cosine. This gives the same sufficient
condition $4L^{-2/3}\le1/4-b$. The zero counts and the
transfer to character sums in Section~\ref{sec:short} are
proved in the text. The companion \texttt{windows\_checks.py}
reproduces the numerical example and tests finite cases.

\Needspace{6\baselineskip}
\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance in
developing the arguments, writing and revising the manuscript,
checking the references and conducting internal reviews. It
also developed and checked the Lean proofs and adapted earlier
code. The formal checks apply to the Lean statements.
The arguments in the paper are proposed proofs.
No claim is made of independent human verification of the
arguments or of the correspondence between the written and
formal statements.

\end{document}